\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in arbitrary residue classes for more than two fifths of the moduli just beyond the square root},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathcal P}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\e}{\mathrm e}

\newcommand{\op}{\mathrm{op}}

\newcommand{\st}{\mathop{\sum}\nolimits^{*}}

\newcommand{\rad}{\operatorname{rad}}
\newcommand{\avg}{\mathop{\mathbb E}}
\newcommand{\res}{\mathcal S}
\newcommand{\gap}{\mathrel{\prec}}
\newcommand{\bd}{\mathcal D}

\begin{document}
\begin{center}
{\LARGE\bfseries Primes in arbitrary residue classes for more than\\[3pt]
two fifths of the moduli just beyond the square root\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $Y=X^{0.50001}$. We give a family of moduli up to $Y$ of lower
density greater than $43\%$ in every interval $(cY,Y]$ for fixed
$0\le c<1$. On this family the sum of the absolute discrepancies
for primes is $O_A(X(\log X)^{-A})$ for each $A>0$. Each modulus
has its own maximum over all reduced classes and all endpoints up
to $X$. The conditions on the moduli involve only divisor sizes.
For a narrower family we reach $X^{0.500225}$. For example we can
use every product $ude$ up to this bound with $X^{0.02275}\le e\le
X^{0.0228}$ and $X^{0.0782}\le d\le X^{0.0947}$.

Two estimates for bilinear forms give the range of divisors.
In Maynard's dispersion argument a divisor can be used at
four positions, with two successive applications of Cauchy--Schwarz.
We count the full common divisors of two determinants with the
corresponding moduli to handle short dual sums. For balanced
products we shorten a matrix trace by integrating an additive
twist in a moment of Kloosterman sums. We prove the density
bound by counting disjoint families of prime factorizations.
The finite calculation uses only integers and is included.
The method leaves prime moduli untreated beyond the classical range.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.22em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{How many moduli allow an arbitrary class?}\label{sec:main}

Suppose we want a theorem on primes in arithmetic progressions
for moduli just above $\sqrt X$. How much of a dyadic interval of
moduli can we retain if we insist on choosing the worst residue
class separately for each modulus? We ask for the same logarithmic
saving as in the Bombieri--Vinogradov theorem \cite{Bomb,Vino,IK}.

For a function $f$ on the positive integers write
\[
  \Delta(f;y;l,a)=\sum_{n\le y} f(n)
          \left(\ind_{n\equiv a\bmod l}
                   -\frac{\ind_{(n,l)=1}}{\varphi(l)}\right),
 \quad
  E(f;X,l)=\max_{(a,l)=1}\ \max_{0\le y\le X}
                 \abs{\Delta(f;y;l,a)}.
\]
We take $X\ge2$ and $f=\Lambda$, the von Mangoldt function,
or $f=\ind_{\PP}$, the indicator of the primes. For every $A>0$
the estimate of interest on a family $\bd$ is
\begin{equation}\label{eq:goal}
            \sum_{l\in\bd}E(f;X,l)\ll_A X(\log X)^{-A}.
\end{equation}
The Elliott--Halberstam conjecture \cite{EH} predicts
\eqref{eq:goal} for all the moduli up to $X^\theta$ for
each fixed $\theta<1$, with a constant also depending on $\theta$.

\begin{thm}\label{th:main}
Put $Y=X^{0.50001}$. There is an explicit family
$\bd_X\subset[1,Y]\cap\Z$ satisfying \eqref{eq:goal} for both
functions, such that for every fixed $0\le c<1$
\begin{equation}\label{eq:percentage}
      \liminf_{X\to\infty}
       \frac{\#(\bd_X\cap(cY,Y])}{(1-c)Y}>0.43 .
\end{equation}
The family depends only on the sizes of divisors of $l$ and
is given below in Theorem~\ref{th:family}.
\end{thm}

For $c=1/2$ all these moduli exceed $\sqrt X$ for large $X$.
In particular, given $A>0$, all but $O_A(Y(\log X)^{-A})$ of
the retained moduli in this interval have
$E(f;X,l)\le (X/l)(\log X)^{-A}$, by using \eqref{eq:goal}
with $2A$. The density in \eqref{eq:percentage} measures
how often the divisor conditions can be met in a fixed
proportion of the whole interval. It gives no estimate in
intervals of length $o(Y)$ or within the prime moduli.
The following
example gives a larger exponent of distribution with a simpler
condition.

\begin{thm}\label{th:example}
Estimate \eqref{eq:goal} holds for both functions on the set of
all integers $l\le Y=X^{0.500225}$ of the form $ude$, with
\begin{equation}\label{eq:example}
          X^{0.02275}\le e\le X^{0.0228},\qquad
          X^{0.0782}\le d\le X^{0.0947}.
\end{equation}
There are no restrictions on the arithmetic structure of $u,d,e$.
Its lower density in every $(cY,Y]$ for fixed $0\le c<1$
is greater than $1/2700$.
\end{thm}

\subsect{The divisor conditions}
For a positive integer $v$ write $\log_X v=(\log v)/\log X$.
The short divisor $V$ below will handle the product of two
variables of very similar lengths. The other divisors allow
us to move from products of lengths close to $X^{2/5}$ and
$X^{3/5}$ to the centre. They need not be taken from a common
factorization except where explicitly indicated.

\begin{thm}\label{th:family}
Fix $0\le\delta_0\le0.000225$ and $\epsilon_0>0$.
Put $Y=X^{1/2+\delta_0}$ and $b_0=1/10-3\delta_0$.
In the following tests require each strict inequality to hold
with a gap of at least $\epsilon_0$ between its two sides.
Take all integers $l\le Y$ satisfying both tests.
\begin{enumerate}
\item Some $V\mid l$ has $z=\log_X V$ satisfying
\begin{equation}\label{eq:centre}
 \delta_0(1+1/\sigma)< z< \frac{1/2}{2s+1+c_s}
\end{equation}
for a row of the table
\begin{equation}\label{eq:table}
\begin{array}{c|rrrr}
 s&6&8&10&12\\ \hline
 \sigma&0.0032&0.0073&0.0100&0.0110\\
 c_s&0.20&0.54&0.90&1.17
\end{array}.
\end{equation}
\item There are positive integers
\[
 R_*\mid l,\quad G_*\mid l/R_*,\quad
      E_1,E_2,E_3\mid R_*,\qquad W\mid l
\]
with respective exponents $\rho,\gamma,e_1,e_2,e_3,w$
in base $X$ satisfying
\begin{align}
 0.1+4\delta_0&<\rho\le0.14,\label{eq:big}\\
 \gamma+e_1+e_2+e_3+6\delta_0&<w<b_0,\label{eq:budget}\\
                 5(\rho-b_0)&<\gamma+2e_1+e_2+e_3 .\label{eq:gain}
\end{align}
The $E_i$ may be equal. Any of them or $G_*$ may be one.
\end{enumerate}
Then \eqref{eq:goal} holds with constants also depending on
$\delta_0,\epsilon_0$. For Theorem~\ref{th:main} take
$\delta_0=10^{-5}$ and $\epsilon_0=10^{-8}$.
\end{thm}

\begin{proof}[Deduction of Theorem~\ref{th:example}]
Use the row $s=10$ of \eqref{eq:table} and take
$V=E_1=E_2=E_3=e$, $R_*=de$, $G_*=1$, $W=d$.
For $\delta_0=0.000225$ the interval \eqref{eq:centre}
contains $[0.02275,0.0228]$ in its interior. Also
\[
  0.02275+0.0782>0.1+4\delta_0,\qquad
  3\cdot0.0228+6\delta_0<0.0782,\qquad
  0.0947+0.0228/5< b_0 .
\]
The last comparison uses all four occurrences of $\log_X e$
in \eqref{eq:gain}. A sufficiently small fixed $\epsilon_0$
therefore works throughout.

To prove the density assertion let $i,j$ count the distinct
prime divisors of $l$ in the intervals for $e,d$, respectively.
These intervals are disjoint. We use
\[
           \ind_{ij>0}\ \ge\ ij-\binom i2 j-i\binom j2 .
\]
For $ij>0$ the right side is one if $i+j\le3$ and
nonpositive otherwise. Average over $cY<l\le Y$.
The density of multiples of a product $P$ of distinct selected
primes is $1/P+O_c(1/Y)$. There are $O(X^{0.2122})$ products
in the three sums. By the prime number theorem and partial
summation, the two sums of prime reciprocals tend to
\[
         a=\log(456/455),\qquad b=\log(947/782).
\]
The sums over pairs of distinct primes in a single interval
are bounded by half the square of the corresponding sum.
Thus the lower density is at least
\[
    ab\left(1-\frac{a+b}{2}\right)
    >\frac2{911}\cdot\frac{330}{1729}
      \left(1-\frac12\left(\frac1{455}+\frac{165}{782}\right)\right)
    >\frac1{2700},
\]
using $2t/(2+t)<\log(1+t)<t$ for $t>0$.
\end{proof}

\begin{cor}\label{cor:smooth}
At $Y=X^{0.5001}$ estimate \eqref{eq:goal} holds on all
$l\le Y$ whose $X^{0.015}$-smooth part is at least $X^{0.116}$.
In particular it holds for all $X^{0.015}$-smooth moduli up to $Y$.
\end{cor}
\begin{proof}
Multiply prime factors of the smooth part, with multiplicities,
to the first exponent at least $0.0102$. This gives
$\log_X V\in[0.0102,0.0252]$, covered by the overlapping
rows $s=10,8$ of \eqref{eq:centre}. Starting afresh, reach
exponent $0.084$ in the same way, giving $w\in[0.084,0.099]$.
Once again start with the whole smooth part. Take a product
$E$ of exponent $a\in[0.020,0.035]$, then multiply on to
the first exponent at least $0.1005$. The resulting $R_*$
has $\rho\in[0.1005,0.1155]$.

Use $G_*=1$, $E_1=E_2=E$. If $a\le0.027$, take $E_3=E$.
Then $3a+0.0006\le0.0816$ and $4a\ge0.080$.
Otherwise take $E_3=1$, so $2a+0.0006\le0.0706$ and
$3a>0.081$. In both cases \eqref{eq:budget} and \eqref{eq:gain}
hold since $5(0.1155-0.0997)=0.079$. Smaller smooth moduli
below $X^{0.116}$ are covered by Bombieri--Vinogradov.
\end{proof}

There is also a use for the divisor $G_*$. At the level of
Theorem~\ref{th:main} take $l$ divisible by distinct primes of
exponents in $[0.006,0.007]$, $[0.030,0.031]$ and $[0.104,0.105]$.
Take these primes for $V,G_*,R_*$, respectively, and use
$W=VG_*$ and $E_1=E_2=E_3=1$. The last inequality follows from
$5(0.105-0.09997)<0.030$. In this example the whole variable
factor $R_*$ is prime. All the gain on the right of
\eqref{eq:gain} comes from the other part of the modulus.

\subsect{Related results}
A fixed class and a class chosen after specifying the modulus
lead to different questions about the primes. For the former
see Bombieri, Friedlander and Iwaniec \cite{BFI,BFIerr} and
Maynard \cite{MayI} and Li \cite[Theorem 1.1]{LiMulti}.
Karalis and Cleveland
\cite[Theorem 1.1]{KC} recently announced a relative error
$O((\log X)^{-1/2+\epsilon})$ for each fixed nonzero class
outside an exceptional set of moduli of relative size
$O_A((\log X)^{-A})$, up to $X^{1-\epsilon}$. The choice of
class and the size of the error on the good moduli both
matter for \eqref{eq:goal}.

Maynard \cite[Theorems 1.1--1.3]{May} considers the maximum over
classes above the square root. His first theorem has an error
containing a term proportional to the excess in the exponent.
His second obtains arbitrary logarithmic savings with the
class fixed on part of the modulus as the remaining factor
varies. His third uses a minorant. Here we use his dispersion
method from Sections 11 and 12 and his estimate for three
smooth factors, Proposition 5.4. We give the precise extra
congruences in the dispersion argument in
Sections~\ref{sec:first} and~\ref{sec:second}.

Myung \cite[Theorems 1.4, 1.6 and 1.7]{Myung} studies the full
maximum. In particular his preprint announces level $0.501$
for $X^{0.00006}$-smooth moduli and levels $0.50005$ and
$0.5002$ for two families with four prescribed prime factors
and a cofactor. His three-factor corollary at a higher level
concerns a specific smooth convolution. In \cite[\S4.2]{Myung}
two choices of the first frequency to sum in a Ramanujan sum
give different estimates on the diagonal. This suggested
the choice of the pair on which to apply Parseval in
Section~\ref{sec:second}. Sections 4.3 and 4.4 of that paper
also use a count with two gcds and a divisor of the common
modulus. Here we retain the full gcds after imposing three
congruences at the second Cauchy--Schwarz step. This gives
the range \eqref{eq:big}--\eqref{eq:gain}.
Taking $u,d,e$ all prime in Theorem~\ref{th:example} near the
upper end of the range for $l$ gives examples outside the
three families just mentioned for primes.

An earlier preprint \cite[Theorem 1.1]{Bal} gave a lower bound of
$0.1025035$ for the lower density at level $0.5000085$ and
reached $0.500072$ with a more restrictive divisor condition.
We use its maximal twelfth moment and its reduction to products.
The earlier matrix argument used a trace of order fourteen
with $q\ge R^{54}$, where $q$ is the fixed part of the
modulus and $R$ the size of the varying part. We need divisors
of many more sizes. By averaging the twist in a moment at
two adjacent vertices, we can use order six with $q\ge R^{12.2}$.
The improvement in the density bound also uses a different
count of the integers with suitable divisors. We stop at the
first successful group of prime factors and count the possible
cofactors recursively in Section~\ref{sec:density}.

\section{Two bilinear estimates and their roles}\label{sec:products}

Write $n\sim N$ for $N<n\le2N$, $e(z)=\exp(2\pi i z)$
and $e_d(z)=e(z/d)$. A quotient inside $e_d$ uses the modular
inverse. A star on a sum of residues restricts it to the units.
For a specified reduced class and its projections put
\[
 I_d(n)=\ind_{n\equiv a\bmod d},\quad
 J_d(n)=\frac{\ind_{(n,d)=1}}{\varphi(d)},\quad
 \Delta_d=I_d-J_d,\qquad
 \mathcal E(f;d)=\max_{(a,d)=1}\abs{\sum_n f(n)\Delta_d(n)}
\]
for finitely supported $f$ in the last expression.
We use $\tau$ for the number of positive divisors and $*$ for
Dirichlet convolution. Implied constants may depend on fixed
exponents and the fixed gaps in the hypotheses.

The reduction to products in Section~\ref{sec:sieve} will give
$NM=x$ with $x=X^{1+o(1)}$ and $x^{0.4}\le N\le x^{0.5}$
whenever there is a group of factors of suitable length.
We first state the two estimates that will cover this interval.

\subsect{Away from the centre}
Take complex sequences supported on $n\sim N,m\sim M$,
bounded by $\tau(n)^B,\tau(m)^B$ for a fixed $B$.
For $\alpha$ impose the Siegel--Walfisz condition
\begin{equation}\label{eq:sw}
 \abs{\sum_{\substack{n\sim N\\(n,d)=1}}\alpha_n\Delta_v(n)}
        \ll_{D} \frac{N\tau(d)^{B'}}{(\log N)^D}
 \qquad (d,v\ge1,\ (a,v)=1)
\end{equation}
for every $D>0$, with $B'$ fixed. The constants in our estimates
may also depend on those in \eqref{eq:sw}.
Write $U\gap V$ for $U\le Vx^{-\eta}$ with a fixed $\eta>0$.
Implicit constants in $\asymp$ for the sizes of divisors below
are fixed.

\begin{prop}\label{prop:away}
Let $NM=x$, $x^{1/2}(\log x)^{-C}\le QR\le x^{0.51}$,
where $C$ is fixed, and put
\[
           K=N/Q,\qquad Z=\max(1,(QR)^2/x).
\]
Use any pairs $q\sim Q,r\sim R$ such that $q$ has a divisor
of size $\asymp G$ and $r$ has divisors of sizes
$\asymp L_1,L_2,L_3$, respectively. All four parameters
are at least one, and one divisor may serve several times.
Suppose
\begin{equation}\label{eq:away}
 \begin{split}
 R\gap Q,\qquad Z\gap K,\qquad
 G L_1L_2L_3 Z^2 K&\gap R,\\
 Z^4 R^2&\gap\sqrt{QG}\,L_1\sqrt{L_2L_3}.
 \end{split}
\end{equation}
Then for $\alpha,\beta$ as above and every $A>0$,
\begin{equation}\label{eq:sum}
             \sum_{q,r}\mathcal E(\alpha*\beta;qr)
                        \ll_A x(\log x)^{-A}.
\end{equation}
\end{prop}

To read these conditions take $QR=x^{1/2+\delta}$, $\delta\ge0$,
and use $\rho,\gamma,e_i$ for the exponents in base $x$ of
$R,G,L_i$. Put $\nu=\log_x N$. Apart from $R\gap Q$,
\eqref{eq:away} says, with fixed gaps,
\begin{align}
 0.5+3\delta-\rho<\nu
           &<0.5-3\delta-\gamma-e_1-e_2-e_3,\label{eq:interval}\\
 5(\rho-0.1+3\delta)&<\gamma+2e_1+e_2+e_3.\label{eq:ineq}
\end{align}
Setting $G=L_1=L_2=L_3=1$ gives the range of
\cite[Proposition 5.1]{May} with power margins. If $L_1$ alone
is used, it pays twice in \eqref{eq:ineq}. This use of
the first congruence is present in \cite[\S12]{May}.
We will use two more congruences, even with $L_2=L_3=L_1$,
and one modulo a divisor of $q$.

\subsect{At the centre}
Here $q$ can be fixed. For squarefree $t\sim R$ coprime to $q$
choose units $a_t\bmod t$, $b_t\bmod q$ independently.
We consider the part from characters of conductor $t$ in
the variable factor, given by
\begin{equation}\label{eq:kernel}
 C_t(m,n)=\prod_{p\mid t} C_{p,a_t}(m,n),\qquad
 C_{p,a}(m,n)=\ind_{mn\equiv a\bmod p}
                    -\frac{\ind_{p\nmid mn}}{p-1}.
\end{equation}
This expression follows from orthogonality at each prime.

\begin{prop}\label{prop:centre}
Choose a row $(s,\sigma,c_s)$ of \eqref{eq:table}.
Let $R\ge2$, $R^{2s+c_s}\le q\le R^C$ with $C$ fixed, and
$0\le u\le\sigma$. Suppose
\begin{equation}\label{eq:lengths}
 \begin{split}
 R^{1-4.1\sigma}&\le K_N=N/q\le R^{1+0.005\sigma},\\
 R^{1-4.1\sigma}&\le K_M=M/q\le R^{1+3.06\sigma-u}.
 \end{split}
\end{equation}
For arbitrary complex coefficients of modulus at most one,
\begin{equation}\label{eq:local}
 S=\abs{\sum_t c_t
    \sum_{\substack{n\sim N,\ m\sim M\\mn\equiv b_t\bmod q}}
         \alpha_n\beta_m C_t(m,n)}
        \ll_C\sqrt{MN}\, R^{1-u-0.005\sigma}.
\end{equation}
The outer sum uses the squarefree labels just specified.
\end{prop}

At $qR=\sqrt{MN}\,R^u$ the right side is smaller than
$MN/q$ by a factor $R^{0.005\sigma}$. In the application,
$u$ will account for all the excess of $qR$ over the square
root. Keeping $u$ in both \eqref{eq:lengths} and
\eqref{eq:local} records the fact that increasing $q$ also
shortens $M/q$.

\subsect{How the ranges meet}
Figure~\ref{fig:cover} shows the use of these two estimates
in Theorem~\ref{th:example}. The smaller factor $e$ enters the
first estimate three times and supplies the variable factor
of the second. A different choice of variable factor covers
the intervening range by the first estimate with trivial divisors.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[->] (0,0)--(12.45,0) node[right] {$\nu$};
\foreach \x/\t in {0/0.4,3/0.425,6/0.45,9/0.475,12/0.5}{
 \draw (\x,0.07)--(\x,-0.07) node[below] {$\t$};}
\draw[ink,very thick] (0,1.30)--(3.708,1.30);
\draw[ink,very thick] (2.70,0.58)--(11.9184,0.58);
\node[right] at (3.85,1.30) {$R_*=de$, all three divisors equal to $e$};
\node[left] at (2.60,0.58) {$W=d$};
\begin{scope}[yshift=-3cm]
\draw[->] (0,0)--(12.45,0) node[right] {$\nu$};
\foreach \x/\t in {0/0.49925,4/0.4995,8/0.49975,12/0.5}{
 \draw (\x,0.07)--(\x,-0.07) node[below] {$\t$};}
\fill[ink!12] (0.96,0.18) rectangle (1.12,1.55);
\draw[ink,very thick] (0,1.30)--(1.12,1.30);
\draw[ink,very thick] (0.96,0.58)--(12,0.58);
\node[right] at (1.25,1.30) {$W=d$};
\node[above] at (7.5,0.60) {balanced estimate with $V=e$};
\end{scope}
\end{tikzpicture}
\caption{Subintervals covered at $\log_X d=0.0782$,
$\log_X e=0.0228$, $\delta=0.000225$. The second axis
enlarges the last $0.00075$ of the first. The shaded overlap
runs from $0.49931$ to $0.49932$.}\label{fig:cover}
\end{figure}

\section{Reduction to nonzero frequencies}\label{sec:reduce}

We prove Proposition~\ref{prop:away} in this and the next
three sections. We follow the dispersion argument of
\cite[\S11]{May} until the first Cauchy--Schwarz inequality
after Poisson summation. We give the reduction because the
upper bound on $R$ will be changed and all the prescribed
divisors must survive in a quantitative form. Use
$\mathcal L=\log x$ in this proof.

\subsect{Removing powers}
The hypotheses give $x^{1/4-o(1)}\le Q<N\le x^{1/2}$ for
large $x$. Indeed $N=QK\gap QR/Z^2\le\sqrt x$.
For $l\asymp QR$ the trivial majorant for the convolution is
a fixed power of $\tau$ on $[x,4x]$, up to constants. Thus
\cite[Lemma 10.9]{May} with shift zero gives
\[
           \mathcal E(\alpha*\beta;l)
                   \ll (x/l)(\tau(l)\mathcal L)^{O_B(1)}.
\]
Use the same bound on each reduced class for the average term.
We may discard $\tau(l)>\mathcal L^{D_1}$ for large $D_1$
by the divisor moment bounds, counting up to $\tau(l)$
representations as $qr$. We may then discard moduli with
powerful part $\prod_{p^j\parallel l,\,j\ge2}p^j>\mathcal L^{D_2}$
for sufficiently large $D_2$. Indeed the number of such
moduli up to $T$ is $O(T\mathcal L^{-D_2/2})$, by summing
reciprocals of powerful integers in dyadic intervals. There
are $O(\sqrt H)$ powerful integers up to $H$ since they are
of the form $i^2 j^3$.

Move to $q$ every prime power in $r$ whose prime occurs
at least twice in $qr$. Trim from each prescribed divisor
all primes of the powerful part. After a further dyadic
subdivision the parameters change at most by fixed powers
of $\mathcal L$, so we may decrease the fixed margins in
\eqref{eq:away}. Multiplicities are at most $\mathcal L^{D_1}$
and we may ask for any larger logarithmic saving. We keep
the notation $Q,R,G,L_i$. We now have $r$ squarefree,
$(q,r)=1$ and a divisor $g\asymp G$ of $q$ with $(g,q/g)=1$.
Choose one such $g$ for each $q$ and one divisor of each
required size for each $r$. We may enlarge the sets after
each subdivision since the individual maxima are nonnegative.

\subsect{Dispersion}
Compare two choices of reduced classes for every pair $q,r$.
The average over the second choice gives the required main term.
Take complex coefficients $c_{q,r}$ of modulus at most one
supported on the indicated pairs. Cauchy--Schwarz in $q,m$
costs $O(QM\mathcal L^{O(1)})$ in the square, using the
second moment of $\beta$. Extend the remaining $m$ sum with
a fixed nonnegative smooth majorant $\psi(m/M)$ supported in
$[1/2,3]$ and expand the square. For any two lists of classes
$a_{q,r},a'_{q,r}$ it suffices to show that
\begin{equation}\label{eq:disp}
 \sum_{q,r_1,r_2} c_{q,r_1}\overline{c_{q,r_2}}
 \sum_{n_1,n_2\sim N}\alpha_{n_1}\overline{\alpha_{n_2}}
 \sum_{\substack{mn_1\equiv a_{q,r_1}\bmod qr_1\\
                 mn_2\equiv a'_{q,r_2}\bmod qr_2}}\psi(m/M)
\end{equation}
is independent of the two lists up to
$O_D(MN^2 Q^{-1}\mathcal L^{-D})$ for each $D$.
The four main terms then cancel with signs $+,-,-,+$.

Let $r_0=(r_1,r_2)\asymp R_0$, $q_0=q r_0$, $P=QR_0$,
$r_i=r_0s_i$ for $i=1,2$ and $U=R/R_0$.
Here $s_i\asymp U$, $(s_1,s_2)=(s_1s_2,q_0)=1$.
We use dyadic sizes including size one. Write
$a=a_{q,r_1},a'=a'_{q,r_2}$. The congruences require
\begin{equation}\label{eq:same}
       n_1/a\equiv n_2/a'\equiv w\bmod q_0,\qquad
           (w,q_0)=(n_1,s_1)=(n_2,s_2)=1.
\end{equation}
They then specify one class of $m$ modulo $q_0s_1s_2$.

\subsect{Large common divisors}
Let $\lambda>0$ be sufficiently small compared with the
margins in \eqref{eq:away}. We can discard $R_0\ge Kx^{-\lambda}$
with a power saving, as in \cite[Lemma 11.1]{May}.
For fixed $q,r_0,s_1,s_2$ the pairs $n_1,n_2$ lie in
a lattice of determinant $q_0$. If they include two linearly
independent vectors then there are $O(N^2/P)$ pairs.
Indeed two independent vectors of length $O(N)$ give covering
radius $O(N)$ by rounding coordinates in their span, so
the disjoint lattice cells fit in a disc of radius $O(N)$.
Counting $m$ now gives a total
\[
 x^{o(1)} P U^2 \frac{N^2}{P}\left(1+\frac M{P U^2}\right).
\]
Otherwise write $(n_1,n_2)=j(v_1,v_2)$ on a primitive integer
direction, ignoring empty sets. The congruences fix $jm$ in
a single class modulo $q_0s_1s_2$ since $v_i$ is a unit
at the corresponding modulus. Factor each product $jm\ll NM$
in $x^{o(1)}$ ways. This part costs at most
$x^{o(1)}(NM+PU^2)$. Dividing both bounds by $MN^2/Q$
gives in total
\[
       \ll x^{o(1)}\left(\frac{ZK}{R_0^2}+\frac1{R_0}
                    +\frac1K+\frac Z{R_0 N}\right),
\]
which suffices. We henceforth have $P\le N x^{-\lambda}$.

\subsect{The mean term}
Poisson summation in $m$ gives a term
$M\widehat\psi(0)/(q_0 s_1s_2)$ on \eqref{eq:same}, where
$\widehat\psi(\xi)=\int\psi(v)e(-\xi v)\dd v$.
Replace the congruence between $n_1$ and $n_2$ in
\eqref{eq:same} by $1/\varphi(q_0)$ with both coprimality
conditions at $q_0$ retained. This gives a quantity independent
of both lists.

For clarity, uniformly in $s_2$ under consideration, we have
\begin{equation}\label{eq:bdh}
 \sum_{v\asymp P}\st_{b\bmod v}
     \abs{\sum_{\substack{n\sim N\\(n,s_2)=1}}
          \alpha_n\left(\ind_{n\equiv b\bmod v}-J_v(n)\right)}^2
       \ll_D N^2\mathcal L^{-D}.
\end{equation}
Here $\tau(s_2)\le\mathcal L^{D_1}$. To check the uniformity,
use orthogonality and group the nonprincipal characters by
conductor $t>1$, writing $v=dt$. Their weight is at most
$1/(\varphi(d)\varphi(t))$. Restrict the coefficients to
$(n,ds_2)=1$. For $t\le\mathcal L^{D_3}$, summing
\eqref{eq:sw} against the primitive character suffices,
since $\sum_{d\le x}\tau(d)^C/\varphi(d)\ll_C\mathcal L^{O_C(1)}$
for fixed $C$. For $t\sim T$ above the cutoff the multiplicative
large sieve \cite[Chapter 7]{IK} gives, before the weight on $d$,
$O(\mathcal L^{O(1)}N(T+N/T))$. Use $T\ll P$ and take $D_3$
large, then the saving in \eqref{eq:sw} still larger.
This proves \eqref{eq:bdh}.

At fixed $s_1,s_2$ apply Cauchy--Schwarz to the sum over
$q,r_0,n_1$ of the error in the $n_2$ sum. The two factors
before the Poisson prefactor are
\[
     \ll (PN)^{1/2}\mathcal L^{O(1)},\qquad
     \ll (N/P)^{1/2}N\mathcal L^{-D/2+O(1)}.
\]
In the second factor a given $q_0$ has at most
$\mathcal L^{D_1}$ representations and each class of $n_2$
determines the class of $n_1$, with $O(N/P)$ representatives.
Thus \eqref{eq:bdh} applies regardless of the choices of
$a,a'$. Multiplying by $O(M/(P U^2))$ and summing over
$s_1,s_2$ proves that the replacement has admissible error.

\subsect{Extracting the frequency divisors}
For all the Poisson sums below, truncate beyond the natural
frequency scale times $x^\xi$, for an arbitrarily small
fixed $\xi>0$. Rapid decay with a sufficiently high power
depending on $\xi$ makes the omitted terms smaller than any
prescribed negative power of $x$. We include these finitely
many losses $x^{O(\xi)}$ in the notation $x^{o(1)}$, choosing
$\xi$ small enough at the end for the strict power gaps.

Set $k=N/P=K/R_0$. The nonzero Poisson frequencies $h_0$ have
$|h_0|\le x^{o(1)}P U^2/M\le x^{o(1)}Zk$ up to negligible
error. Write
\[
 d_i=(h_0,s_i),\quad s_1=d_1 t,\quad s_2=d_2 u,\qquad
              h_0=d_1d_2 h .
\]
By symmetry take $d_1\le d_2$. For the rest of this proof
$A,B$ denote lengths
\begin{equation}\label{eq:sizes}
 t\asymp A=\frac{R}{R_0d_1},\qquad u\asymp B=\frac{R}{R_0d_2},
 \qquad |h|\asymp H\ll x^{o(1)}\frac{Z k}{d_1d_2}.
\end{equation}
In nonempty sums $A,B,H\gg1$.
Split positive and negative frequencies and use a single
sign throughout each sum. We keep the sign in $h$, including
when $h<0$.
The weight $\widehat\psi(Mh/(q_0tu))$ can be separated by
partial summation on the three intervals at fixed $q,r_0$.
Indeed each mixed derivative in the scaled variables is bounded
by rapid decay, and the resulting subintervals may depend on
$q,r_0$. After extracting the factor $O(M/(P U^2))$,
the other size factors separate as well.

Fix $d_1,d_2$. By the Chinese remainder theorem the resulting
sum at $q,r_0$ has the form
\begin{align}
 \res_3={}&\sum_{t,u,h} c_t c'_u c''_h
 \st_{w\bmod q_0} e_{q_0}\left(\frac{h}{tu w}\right)
 \sum_{\substack{n_1\sim N,\ n_1\equiv b_t w\bmod q_0\\(n_1,d_1t)=1}}
  \alpha'_{n_1} e_t\left(\frac{a_t h}{u n_1}\right)
 \notag\\
 &\hspace{35mm}\times
 \sum_{\substack{n_2\sim N,\ n_2\equiv b'_u w\bmod q_0\\(n_2,d_2u)=1}}
  \beta'_{n_2} e_u\left(\frac{a'_u h}{t n_2}\right).\label{eq:S3}
\end{align}
The residues $b_t,b'_u$ are $a,a'$ modulo $q_0$ and $a_t,a'_u$
are $a/q_0,a'/q_0$ modulo $t,u$. The factors $d_1,d_2$ cancel
from all three phases. The labels $t,u$ are squarefree,
$(t,u)=(tu,q_0d_1d_2)=(h,tu)=1$.
All the separate restrictions can be put in coefficients of
modulus at most one, rescaling the original sequences by $x^{o(1)}$.
The only joint restrictions on $t,u,h$ are the indicated
coprimalities.

Let $\avg$ mean $P^{-1}\sum_{q,r_0}$ over the allowed pairs
in the fixed ranges. We claim it suffices to prove
\begin{equation}\label{eq:target3}
                \avg|\res_3|\gap P k^2 R_0 A B.
\end{equation}
Indeed $P k^2 R_0=N^2/Q$, and
$\sum_{d_1,d_2}AB\ll U^2\mathcal L^2$. Multiplication by
$P$ and by $M/(P U^2)$ therefore gives a power saving over
$MN^2/Q$. In the proof of \eqref{eq:target3} the gap in
$\gap$ can decrease by a fixed factor a bounded number of times.

\section{The first separation and small conductors}\label{sec:first}

We have $k\ge x^\lambda$ in the remaining range.
We will remove the $n_1$ coefficients of \eqref{eq:S3} by
Cauchy--Schwarz. Before doing so we group the summands in
classes modulo a divisor of $t$. We first give the transform
bounds that explain the advantage of this grouping.

\subsect{A progression sum}
For a smooth nonnegative fixed majorant $\chi$ of the dyadic
cutoff, a unit $b\bmod q_0$ and squarefree $t\ll R$ coprime
to $q_0$, let
\[
  F_t(w,z)=\sum_{\substack{n\equiv bw\bmod q_0\\(n,t)=1}}
          \chi(n/N)e_t(z/n),\qquad D=(t,z),\quad T=t/D .
\]
The residue $b$ is suppressed. We call $T$ the conductor
of the inverse phase. Use $\norm{\widehat F_t}_1$ for the sum
of the absolute values of the coefficients in the Fourier
expansion in $w$ on $\Z/q_0\Z$. Then
\begin{equation}\label{eq:F}
 \norm{\widehat F_t}_1\ll x^{o(1)}(\sqrt T+k/T),\qquad
 \sum_{w\bmod q_0}\abs{F_t(w,z)}^2
                 \ll x^{o(1)}P(k+k^2/T^2).
\end{equation}
Indeed, writing $S(a,b;c)=\sum_{y\bmod c}^*e_c(a/y+by)$,
Poisson summation gives
\[
 F_t(w,z)=\frac{N}{q_0t}\sum_{\ell\in\Z}
   \widehat\chi\left(\frac{\ell N}{q_0t}\right)
   S(z,\ell/q_0;t)e_{q_0}(\ell b w/t).
\]
Keep $|\ell|\le x^{o(1)}t/k$ with negligible error as above.
The frequencies are distinct modulo $q_0$ since $R\gap Q$.
The sum at $\ell=0$ has modulus at most $D$ by the Ramanujan
sum formula. Otherwise the Weil bound at $T$ and the
Ramanujan sum at $D$ give $x^{o(1)}\sqrt T(\ell,D)$,
since $(D,T)=1$. For $a=1,2$ use
$\sum_{0<|\ell|\le Z_1}(\ell,D)^a\ll Z_1D^{a-1}\tau(D)$
by summing over divisors. This proves \eqref{eq:F} by the
triangle inequality and Parseval. We also have the trivial
uniform bound $O(k)$ since $k\ge1$.

\subsect{Divisors after extraction}
In $r_1=r_0d_1t$ intersect its prescribed divisor of size
$\asymp L_1$ with $t$ by taking their gcd. This gives
$e_t\mid t$ of size $\asymp I$ for a dyadic $I$. Similarly
in $r_2=r_0d_2u$ obtain $f_u,f'_u\mid u$ with dyadic sizes
$J,J'$ from the prescribed divisors of sizes $\asymp L_2,L_3$.
We may split \eqref{eq:S3} according to all three sizes,
at logarithmic cost, \emph{before} squaring. Thus
\begin{equation}\label{eq:I}
 \frac{L_1}{R_0d_1}\ll I\ll L_1,\qquad
 \frac{L_2}{R_0d_2}\ll J\ll L_2,\qquad
 \frac{L_3}{R_0d_2}\ll J'\ll L_3 .
\end{equation}
All witnesses can depend on the fixed $q,r_0,d_1,d_2$.

For fixed $t,n_1$ the class $w$ is determined. Separate
the summands of \eqref{eq:S3} according to
\begin{equation}\label{eq:class1}
                         h/u\bmod e_t .
\end{equation}
Cauchy--Schwarz in $t,n_1$ and this class, followed by
extending the sum of squares in $n_1$ with the weight $\chi$,
gives $|\res_3|^2\ll N A I\res_4$. Drop $(n_1,d_1)=1$
by positivity before expanding, retaining $(n_1,t)=1$.
Write $v,j$ for the second copies of $u,h$ and put
\[
    \Delta=hv-ju,\quad D=(\Delta,t),\quad T=t/D,\qquad
    U_{u,c}(w)=\sum_{\substack{n\sim N,\ n\equiv b'_u w\bmod q_0\\
                                      (n,d_2u)=1}}
                              \beta'_n e_u(a'_u c/n).
\]
Then with $\lambda_{u,h}=c'_u c''_h$ the expanded sum is
\begin{equation}\label{eq:S4}
 \res_4=\sum_{u,v}\st_{w\bmod q_0}
 \sum_{\substack{t,h,j\\e_t\mid\Delta}}
  \lambda_{u,h}\overline{\lambda_{v,j}}\,
  F_t\left(w,\frac{a_t\Delta}{uv}\right)
  e_{q_0}\left(\frac{\Delta}{tuv w}\right)
  U_{u,h/t}(w)\overline{U_{v,j/t}(w)} .
\end{equation}
Here $b=b_t$ in $F_t$. Each of $(t,u,h),(t,v,j)$
obeys its restrictions from \eqref{eq:S3}.
The new congruence implies $T\ll A/I$.
By Cauchy--Schwarz in the average, \eqref{eq:target3} follows
if we prove
\begin{equation}\label{eq:target4}
                 \avg|\res_4|\gap P k^3 R_0^2 A B^2/I.
\end{equation}

\subsect{Removing small conductors before squaring again}
For fixed $u$, orthogonality gives
\begin{equation}\label{eq:U}
       \sum_{w\bmod q_0}\sum_{c\bmod u}|U_{u,c}(w)|^2
                         \ll P k(B+k).
\end{equation}
Indeed the remaining pairs of integers are congruent modulo
$q_0u$, with an extra factor $u$.
We can ignore $e_t\mid\Delta$ after taking absolute values
in the following two cases.

If $\Delta=0$, reduction of $h/u=j/v$ gives $h=j,u=v$.
At fixed $u$ and fixed unit $c=h/t\bmod u$ there are
$O(HA/B)$ choices of $h,t$ since $A\ge B$. Use $F_t\ll k$
and \eqref{eq:U}. The bound $O(Pk^2 HA(B+k))$ divided by
the target of \eqref{eq:target4} gives
\[
 \ll\frac{I H}{k R_0^2 B}(1+k/B)
       \ll x^{o(1)} I\left(\frac ZR+\frac{Z^2 K^2}{R^2}\right),
\]
where $d_1d_2\ll x^{o(1)}Zk$ by \eqref{eq:sizes}.
Both terms save a power by \eqref{eq:away}.

Suppose $\Delta\ne0$, $T\le k^{2/3}$ and $D\asymp D_0$.
Then $F_t\ll x^{o(1)} k D_0/A$ by \eqref{eq:F}.
At fixed $u,c$ as above there are at most
\begin{equation}\label{eq:smallcount}
                    x^{o(1)} H^2 A/D_0
\end{equation}
choices of $h,j,t,v$. When $D_0\le B$, choose $h,j$,
then $t$ in one class modulo $u$, then $D\mid t$ and $v$
in one class modulo $D$ since $(h,t)=1$.
When $D_0>B$, choose $h,T$ and the nonzero integer
$z=\Delta/D\ll HB/D_0$ in absolute value.
We have $D\equiv h/(cT)$ and $v\equiv z/(cT)\bmod u$.
There are $O(1+D_0/B)$ choices of the pair $D,v$ and
$j$ is determined. This proves \eqref{eq:smallcount}
in both ranges.

Bound the product of the two $U$ factors by the mean of
their squared moduli. By symmetry, \eqref{eq:smallcount}
and \eqref{eq:U}, the ratio to the target is at most
\[
          x^{o(1)}\frac{I H^2}{k A R_0^2}(1+k/B)
                   \ll x^{o(1)} I Z^2 K/R,
\]
again sufficient. There are only logarithmically many choices
of $D_0$. We are left with $\Delta\ne0$, $T>k^{2/3}$.

\section{Three more classes and the diagonal}\label{sec:second}

In the remaining part of \eqref{eq:S4} fix a dyadic range
$D\asymp D_0$. Expand $U_{u,h/t}$ and $U_{v,j/t}$, with integers
$n_2,n_3$. Before applying Cauchy--Schwarz a second time,
separate the inner sum over $t,h,j$ by the three residues
\begin{equation}\label{eq:class2}
             \frac{\Delta}{tuv}\bmod g,\qquad
             \frac{h}{t}\bmod f_u,\qquad
             \frac{j}{t}\bmod f'_v .
\end{equation}
All denominators are invertible at the indicated moduli.
Even if $f_u$ and $f'_v$ share primes one can sum over all
pairs of classes. Cauchy--Schwarz in these residues and
$u,v,w,n_2,n_3$ costs $O(GJJ' B^2 P k^2)$ in the square,
since there are $O(k)$ choices per integer in one class
modulo $q_0$. Keep $(n_2,u)=(n_3,v)=1$ in the sum of squares,
discard their coprimality conditions at $d_2$, and majorise
their intervals smoothly. Call this sum of squares $\res_5$.
In view of \eqref{eq:target4} it suffices to prove
\begin{equation}\label{eq:target5}
          \avg\res_5\gap
        \mathcal B=\frac{P k^4 R_0^4 A^2 B^2}{G I^2 JJ'} .
\end{equation}

Write $t',h',j'$ for the new copy. Attach primes to
$\Delta,D,T$ for this copy and put
\[
 P_2=ht'-h't,\quad P_3=jt'-j't,\qquad
 C=t'\Delta-t\Delta'=vP_2-uP_3.
\]
We have
\begin{equation}\label{eq:constraints}
 e_t\mid\Delta,\quad e_{t'}\mid\Delta',\quad
      f_u\mid P_2,\quad f'_v\mid P_3,\qquad g\mid C .
\end{equation}
The first four congruences lower the conductors at the four
progression sums. The last turns one factor of a Kloosterman
sum into a Ramanujan sum. More precisely, for each tuple
$t,t',u,v,h,h',j,j'$ the expansion has a coefficient
of modulus at most one times
\begin{align}
 \mathcal W={}&\st_{w\bmod q_0} e_{q_0}\left(\frac{C}{tt'uv w}\right)
   F_t\left(w,\frac{a_t\Delta}{uv}\right)
   \overline{F_{t'}\left(w,\frac{a_{t'}\Delta'}{uv}\right)}
      \notag\\
 &\hspace{26mm}\times
   F_u\left(w,\frac{a'_uP_2}{tt'}\right)
   \overline{F_v\left(w,\frac{a'_vP_3}{tt'}\right)}.
                                                     \label{eq:four}
\end{align}
The suppressed multipliers in the four progressions are
$b_t,b_{t'},b'_u,b'_v$. In particular the class assignments
may vary with the labels. We distinguish $C=0$ as an
integer from $C\ne0$, even when the latter vanishes modulo $q_0$.

\subsect{Equal fractions}
Let $C=0$. Reducing $\Delta/t=\Delta'/t'$ gives $T=T'$.
Write $u=dU_1$, $v=dV_1$ with $d=(u,v)\asymp W_0$ and
$U_1,V_1\asymp B/W_0=B_0$. Then for some $a\in\Z$
\begin{equation}\label{eq:diagonal}
          hD'-h'D=U_1 a,\qquad jD'-j'D=V_1 a .
\end{equation}
The first two factors $F$ in \eqref{eq:four} cost together
at most $x^{o(1)}P k$ in the sum of absolute products over
$w$, by Cauchy--Schwarz and \eqref{eq:F}, as $T>k^{2/3}$.

If $a=0$, coprimality gives $h=h'$, $D=D'$ and hence
$t=t',j=j'$. Given $u,v,h,j$ the divisor $e_t$ divides
$\Delta\ne0$. Thus $t$ has at most $x^{o(1)}A/I$ possibilities.
Bound each of the last two factors by $O(k)$. The ratio of
this contribution to $\mathcal B$ is at most
\[
 x^{o(1)}\frac{G I JJ'H^2}{k A R_0^4}
          \ll x^{o(1)}G L_1L_2L_3 Z^2 K/R,
\]
as required. This is the reason for removing $\Delta=0$
before the second separation.

\subsect{The other solutions on the diagonal}
For $a\ne0$ the two last conductors are both $T_2=d/(a,d)$
by \eqref{eq:diagonal}, since $P_2=TU_1a$, $P_3=TV_1a$
and $(T,uv)=1$. If $T_2\ge\sqrt k$, use \eqref{eq:F} in
mean square on these two factors and in supremum norm on
the first two. If $T_2<\sqrt k$, use mean square on the
first two and $O(k)$ on each of the others. This choice
of where to apply Parseval gives
\begin{equation}\label{eq:choice}
              |\mathcal W|\ll x^{o(1)} Pk(T+k^2).
\end{equation}

To count the tuples, choose $d,U_1,V_1,h,j$, then
$D\mid hV_1-jU_1\ne0$ since $(D,d)=1$. There are
$O(HD_0/B_0)$ choices of the nonzero integer $a$.
The first relation of \eqref{eq:diagonal} determines $D'$
modulo $D$, as $(h,D)=1$, so there are $O(1)$ choices for
$D'\asymp D_0$. The pair $h',j'$ is then fixed.
Finally there are $O(A/D_0)$ choices of $T$. The count is
\[
 \ll x^{o(1)} W_0 B_0^2 H^2 \frac{HD_0}{B_0}\frac{A}{D_0}
          =x^{o(1)} A B H^3 .
\]
Using $T\ll A/I$ in \eqref{eq:choice}, the ratio to
$\mathcal B$ is at most
\begin{align*}
 &x^{o(1)}\frac{G I^2 JJ'}{R_0^4 A B}
        \left(\frac Hk\right)^3(A/I+k^2)\\
 &\qquad\ll x^{o(1)} G L_1^2 L_2L_3 Z^3
                  \left(\frac1{L_1 R}+\frac{K^2}{R^2}\right).
\end{align*}
The first term saves a power by $Z\gap K$ and \eqref{eq:away}.
The second is bounded, up to $x^{o(1)}$, by the square of
$G L_1 L_2L_3 Z^2 K/R$. This completes the case $C=0$.

\section{Counting the full common divisors}\label{sec:counts}

We finish Proposition~\ref{prop:away} by treating $C\ne0$.
A very small conductor at $u$ or $v$ might give a large
zero frequency in \eqref{eq:F}. Such a conductor also imposes
a stronger congruence on $t'$. We will count the congruence
at its actual modulus.

\subsect{Two determinants}
Take dyadic ranges
\[
           (P_2,u)=F_u\asymp F,\qquad
           (P_3,v)=F'_v\asymp F' .
\]
Thus $J\ll F\ll B$, $J'\ll F'\ll B$.
For given $h,h',j,j'$ the number of possible quadruples
$t,t',u,v$, counting all choices of witnesses in the first
four conditions of \eqref{eq:constraints}, is at most
\begin{equation}\label{eq:count}
        x^{o(1)}\frac{A^2B^2}{I^2 F F'}
                   \left(1+\frac{I F F'}{A}\right).
\end{equation}
This bound does not require the witness choices to be fixed
independently of the modulus being averaged.

To see this, fix $u,v$ and divisors $F_u\mid u,F'_v\mid v$
of the indicated sizes. The choices of $f_u,f'_v$ among
their divisors cost at most $x^{o(1)}$. Choose
$e\mid\Delta,e'\mid\Delta'$ of size $\asymp I$ in
$x^{o(1)}$ ways since both integers are nonzero.
There are $O(A/I)$ choices of $t$ divisible by $e$.
The congruences
\[
       ht'\equiv h't\bmod F_u,\qquad
       jt'\equiv j't\bmod F'_v
\]
put $t'$ in at most one class modulo $[F_u,F'_v]$, where
brackets denote least common multiple. Indeed $(h,u)=(j,v)=1$.
Also $e'\mid t'$ and $(e',uv)=1$. This gives
$O(1+A(F_u,F'_v)/(I F F'))$ choices. Finally
\[
   \sum_{u,v}\ \sum_{\substack{F_u\mid u,\ F'_v\mid v\\
                                F_u\asymp F,\ F'_v\asymp F'}}
          (F_u,F'_v)
   \ll \frac{B^2}{F F'}\sum_{d\asymp F,\ d'\asymp F'}(d,d')
   \ll x^{o(1)}B^2 ,
\]
by summing over common divisors. This proves \eqref{eq:count}.
It includes $P_2=0$ or $P_3=0$, since we selected divisors
of $u,v$ in those two places.

\subsect{A Ramanujan sum on the common modulus}
Expand the four series in \eqref{eq:four}. The sum over $w$
at fixed Fourier indices is a Kloosterman sum at modulus
$q_0$, with arguments $C/(tt'uv)$ and a linear form $J_0$
in the four indices with unit coefficients. We have
$(g,q_0/g)=1$ and $g\mid C$. The factor at $g$ is a
Ramanujan sum, bounded by $(J_0,g)$. At $q_0/g$ the Weil
bound \cite[Lemma 10.4]{May} gives
\begin{equation}\label{eq:remaining}
                  \ll x^{o(1)}\sqrt{P/G}\,(C,q_0/g)^{1/2}.
\end{equation}

The first two series have joint cost at most
$x^{o(1)} A/I$ in absolute sum by \eqref{eq:F}, since
$k^{2/3}<T,T'\ll A/I$. For the last two, including the
weight $(J_0,g)$, we claim a joint cost
\begin{equation}\label{eq:last}
 \ll x^{o(1)}\frac{B}{\sqrt{F F'}}
           \left(1+\frac{k F}{B}\right)
           \left(1+\frac{Gk F'}{B}\right).
\end{equation}
Indeed, hold the other three Fourier indices fixed and use
the weight on the last index $\ell$. Write $D_v=F'_v$
and $T_v=v/D_v$. The term $\ell=0$ costs $O(Gk/T_v)$.
For the others use
\[
    \sum_{0<|\ell|\le V}(\ell,D_v)(J_0(\ell),g)
             \ll x^{o(1)}(V+D_v G).
\]
For each pair of divisors of $D_v,g$ there is a single
class modulo their product, by $(D_v,g)=1$ and the unit
coefficient. With $V=x^{o(1)}v/k$ and the Fourier bound
$x^{o(1)}(k/v)\sqrt{T_v}(\ell,D_v)$ this gives a total
including zero of
\[
     \ll x^{o(1)}
       \left(\sqrt{T_v}+\frac{Gk}{\sqrt{T_v}}+\frac{Gk}{T_v}\right).
\]
Apply \eqref{eq:F} to the third series with conductor $u/F_u$.
Using $T_v,u/F_u\ge1$ gives \eqref{eq:last}.

The crucial averaging is now elementary. With the tuple
and its original four frequencies fixed, $\Delta,\Delta',C$
are independent of $q,r_0$. As $C\ne0$ there are only
$x^{o(1)}$ choices of $g\mid C$. For each one,
\begin{equation}\label{eq:moduli}
 \frac1P\sum_{q/g\asymp Q/G}\ \sum_{r_0\asymp R_0}
           (C,(q/g)r_0)^{1/2}\ll x^{o(1)}/G .
\end{equation}
Group by the product, which has at most $x^{o(1)}$
representations, and sum over divisors of $C$.
The bounds on the Fourier series were uniform in the
class assignments. The tuple ranges may be enlarged to fixed
intervals of comparable length and the possible witnesses in
\eqref{eq:count} were counted without using $q,r_0$.
Consequently \eqref{eq:moduli} pays for the factor $G$ of
Cauchy--Schwarz, leaving the gain $G^{1/2}$ in \eqref{eq:remaining}.

\subsect{Restoring the original sizes}
Multiply \eqref{eq:count}, the $O(H^4)$ choices of
$h,h',j,j'$, the factor $x^{o(1)}A/I$, and the bounds
\eqref{eq:remaining}--\eqref{eq:moduli}. After division by
$\mathcal B$ in \eqref{eq:target5} we obtain
\begin{equation}\label{eq:ratio}
 x^{o(1)}\frac{A B}{\sqrt{P G}\, R_0^4 I\sqrt{JJ'}}
                \left(\frac Hk\right)^4\mathcal P ,
\end{equation}
where, with $s_1=F/J,s_2=F'/J'$, we have
\begin{align*}
 \mathcal P&=(s_1s_2)^{-3/2}
    \left(1+\frac{IJJ'}{A}s_1s_2\right)
    \left(1+\frac{kJ}{B}s_1\right)
    \left(1+\frac{GkJ'}{B}s_2\right)\\
 &\ll \left(1+\frac{kJ}{B}\right)
             \left(1+\frac{GkJ'}{B}\right)
    +\frac{IJJ'}{A}
       \left(1+k\sqrt{J/B}\right)\left(1+Gk\sqrt{J'/B}\right).
\end{align*}
For the second line use $1\ll s_1\ll B/J$, $1\ll s_2\ll B/J'$.
This is the benefit of counting the full common divisors.
The loss from the end of the progression in $t'$ still
carries the small factor $IJJ'/A$.

Put $U_0=G L_1L_2L_3 K/R\le1$. By \eqref{eq:sizes} and
\eqref{eq:I}, $kJ/B,GkJ'/B\ll d_2 U_0$.
The constant term in the second product with its prefactor
is $O(R_0d_1)$, the linear terms are $O(d_1 U_0)$,
and the quadratic term is
\[
        \frac{G I (JJ')^{3/2} k^2}{AB}\ll d_1d_2 U_0^2 .
\]
Hence $\mathcal P\ll d_2^2+R_0d_1+d_1d_2$.
Replacing $I\sqrt{JJ'}$ in the denominator of \eqref{eq:ratio}
by $L_1\sqrt{L_2L_3}$ costs $O(R_0^2 d_1d_2)$.
All these losses are absorbed by $R_0^{-4}(d_1d_2)^{-4}$
using \eqref{eq:sizes}. Thus \eqref{eq:ratio} is bounded by
\[
          x^{o(1)}\frac{Z^4 R^2}{\sqrt{QG}\,L_1\sqrt{L_2L_3}},
\]
which saves a fixed power by \eqref{eq:away}. This proves
\eqref{eq:target5}, then \eqref{eq:target4} and \eqref{eq:target3}.
The reduction in Section~\ref{sec:reduce} completes the proof
of Proposition~\ref{prop:away}.

\section{A moment with an integrated twist}\label{sec:moments}

We turn to Proposition~\ref{prop:centre}. At the end of the
matrix argument we will have a product of short sums with a
common variable in their additive twists. Keeping this variable
in the moment allows us to use a shorter trace. Here we prove
the estimates for one of the sums.

For prime $p$ and squarefree $D$ define real functions
\[
 K_p(z)=p^{-1/2}\st_{r\bmod p}e_p(r+z/r),\;
 L_p(z)=\ind_{p\nmid z}\left(K_p(z)-\frac1{(p-1)\sqrt p}\right).
\]
Set $L_D(z)=\prod_{p\mid D}L_p(z)$.
For $H\ge1$ let $c(k)$ be bounded by one and of bounded total
variation, independently of the unit $x\bmod D$. In this
section $x$ is a multiplier. Write
\[
 F_x(\theta)=\frac1H\sum_{|k|\le H} c(k)L_D(xk)e(\theta k),
 \quad
 M_s=\frac1{\varphi(D)}\st_{x\bmod D}
             \int_0^1 |F_x(\theta)|^s\dd\theta .
\]
We take $D,H$ at most polynomial in $R$.

\begin{lem}\label{lem:four}
For every squarefree $D$ we have
\begin{equation}\label{eq:mfour}
          M_4\ll R^{o(1)}(H^{-2}+H^{-1} D^{-1/2}).
\end{equation}
This bound does not require the variation assumption.
\end{lem}
\begin{proof}
For units $z_1,\ldots,z_4$ at a prime $p$ whose classes cannot
be partitioned into two equal pairs, we use
\begin{equation}\label{eq:localfour}
 \frac1{p-1}\st_{x\bmod p}\prod_{i=1}^4 L_p(xz_i)\ll p^{-1/2}.
\end{equation}
This follows from \cite[Corollary 3.3]{FKM} with rank two,
the four maps $x\mapsto z_i x$ and zero additive twist.
At least one map occurs with odd multiplicity.
Here is a direct proof in this case. Replace $L_p$ by $K_p$
at cost $O(p^{-3/2})$ by Weil, and average over all $x$
at further cost $O(p^{-1})$. Orthogonality gives
\[
             p^{-2}\sum_{\substack{r_i\in\F_p^\times\\
                             \sum z_i/r_i=0}} e_p\left(\sum r_i\right)
                     =p^{-2}(pN_1-N_0),
\]
where $N_0$ counts projective classes of these tuples
and $N_1$ those also satisfying $\sum r_i=0$.
This identity follows by summing over scalar multiples.
Coordinatewise inversion gives $N_0=p^2+O(p)$.

On the plane $\sum r_i=0$ the additional equation is the cubic
$\sum_i z_i\prod_{j\ne i}r_j=0$. No coordinate line is a
component, by restriction to that line. On any other line over
the algebraic closure, the four coordinates restrict to
nonzero binary linear forms $A_i$. If the line is a component,
the identity $\sum z_i/A_i=0$ forces every direction of the
forms to be repeated, by considering poles. They cannot all
be proportional on a projective line, so form two pairs in
independent directions. The identity $\sum A_i=0$ makes the
forms in each pair opposite. Then $\sum z_i/A_i=0$ gives
equal $z_i$ in each pair, a contradiction. Thus the cubic is
geometrically irreducible since any factorization would have
a linear factor. Its normalization has genus at most one.
The Hasse--Weil bound \cite[Chapter 11]{IK} gives
$N_1=p+O(\sqrt p)$, as the singularities and the coordinate
lines affect the count by $O(1)$. This proves \eqref{eq:localfour}.

Integration in the fourth moment forces the integer equation
$a+b=c_1+d$. For an odd $p\mid D$ a nonzero product requires
four units. In this case two equal pairs imply
$p\mid(a-c_1)(b-c_1)$, including the pairing $a=b,c_1=d$
modulo $p$. By the Chinese remainder theorem,
\eqref{eq:localfour} and the trivial bound in the exceptional
cases, the mean of the product is at most
\[
           R^{o(1)} D^{-1/2}(D,(a-c_1)(b-c_1))^{1/2}
\]
in absolute value. The prime 2 costs a constant.
The two integer equalities $a=c_1$ or $b=c_1$ contribute
$O(R^{o(1)} H^{-2})$. Otherwise bound the gcd by the product
of the two separate gcds and use
$\sum_{0<|t|\le2H}(D,t)^{1/2}\ll H\tau(D)$ on each
difference. With $O(H)$ choices of $c_1$ this gives
\eqref{eq:mfour}.
\end{proof}

\subsect{Two further inputs}
Completion with an arbitrary additive twist gives
\begin{equation}\label{eq:complete}
         |F_x(\theta)|\ll R^{o(1)}(\sqrt D/H+D^{-1/2}).
\end{equation}
Indeed the unnormalised additive transform of $L_p$ is
$O(\sqrt p)$ by orthogonality in the definition of $K_p$.
Use the Chinese remainder theorem, divide into intervals of
length at most $D$, and use the $O(\log(2D))$ bound for
the sum of absolute normalized Fourier coefficients of a
twisted interval, followed by partial summation.

For $R^{0.27}\le D\le4R^2$, $R^{0.9}\le H\le R^{1.051}$
we use \cite[Proposition 3.1]{Bal}, which asserts
\begin{equation}\label{eq:oldmoment}
 \st_{x\bmod D}
 \left(\frac1H\sup_{I\subset[-H,H],\,\theta\in\R}
              \abs{\sum_{k\in I}L_D(xk)e(\theta k)}\right)^{12}
                         \ll DR^{1/2+o(1)}H^{-2}
\end{equation}
for squarefree $D$, with $I$ running over intervals.
Its proof uses the stratification of complete Kloosterman
sums in \cite[Theorems 4.3 and 4.4]{KMS}, with the numbering
of version 5. We need the maximum over the twist inside
the sum and the factor $D$ for the modulus actually left at
a vertex. By partial summation and $D/\varphi(D)=R^{o(1)}$
this controls the mean of $\sup_\theta|F_x(\theta)|^{12}$.
For each $x$ Parseval gives
$\int_0^1|F_x(\theta)|^2\dd\theta\ll R^{o(1)}/H$.
Multiplication yields
\begin{equation}\label{eq:m14}
                      M_{14}\ll R^{1/2+o(1)}H^{-3}.
\end{equation}

\begin{lem}\label{lem:moment}
For $R\le D\le4R^2$, $R^{1-\eta}\le H\le R^{1.051}$,
$0\le\eta\le0.08$ and any real $5<s\le14$ we have
\begin{equation}\label{eq:moment}
             M_s\ll R^{-2-(s-5)/18+(s+13)\eta/9+o(1)}.
\end{equation}
\end{lem}
\begin{proof}
Put $D=R^{2-z}$ and allow $0\le z\le1$ up to
$O(1/\log R)$. Set $\lambda=(s-4)/10$.
For $z\le2\eta$, interpolation between \eqref{eq:mfour}
and \eqref{eq:m14} gives exponent
$-2-\lambda/2+(2+\lambda)\eta+o(1)$, sufficient since
$(14-s)(1-2\eta)\ge0$. For $z\ge2\eta$ the same interpolation
and the product of \eqref{eq:mfour} with the $(s-4)$-th
power of \eqref{eq:complete} give two upper bounds on
the exponent in excess of $-2$, up to $o(1)$,
\[
   -\lambda/2+(1-\lambda)z/2+(1+2\lambda)\eta,\qquad
                   -(s-5)z/2+(s-3)\eta .
\]
The first is nondecreasing and the second decreasing.
They agree at $z=1/9+16\eta/9\in[2\eta,1]$, giving
\eqref{eq:moment}. The constants and the $o(1)$ are uniform
in $5<s\le14$, since the initial three bounds are independent
of $s$ and all powers used above lie in a bounded interval.
\end{proof}

\subsect{Transfer from the discrete mean}
The number of common prime factors will lead to different
real moment orders at different vertices. We need an inequality
for a translated grid even when the power is not an even integer.
If $P$ is a trigonometric polynomial of degree at most $H$,
$q>4\lceil H\rceil$ and $m\ge1$, then for any $\gamma\in\R$,
\begin{equation}\label{eq:grid}
 \frac1q\sum_{b\bmod q}|P(b/q+\gamma)|^m
                \le3^m\int_0^1|P(\theta)|^m\dd\theta .
\end{equation}
Indeed put $h=\lceil H\rceil$ and use the Fej\'er kernel
$F_h(t)=h^{-1}|\sum_{0\le n<h}e(nt)|^2$.
Convolution with $2F_{2h}-F_h$ reproduces $P$, by its Fourier
coefficients. The majorant $2F_{2h}+F_h$ has integral three
and mean three on any translated grid of this order. Apply
H\"older with this majorant, then average the resulting integral
over the grid. This gives \eqref{eq:grid}, also an upper bound
if the sum is restricted to units.

\section{The trace for balanced products}\label{sec:cycle}

We now form a trace of order $s$ for \eqref{eq:local}.
We adapt \cite[\S\S2, 5]{Bal}. We give the construction and
its estimates to track the effects of the new order and
of the parameter $u$.

\subsect{Crossing the indices}
Choose fixed smooth real functions $\chi,\psi$ supported on
$[1/2,3]$ and equal to one on $[1,2]$. For a unit $w\bmod q$
form the fibres
\[
          \mathcal I_i(w)=\{n\in[N/2,3N]\cap\Z:
                          n\equiv w/b_i\bmod q\},
            \qquad b_i=b_{t_i},
\]
one for each admissible label $t_i$. On their disjoint union
form the real symmetric matrix $B(w)$ with entries
\begin{equation}\label{eq:B}
 B_{i n_i,j n_j}(w)=\frac{\chi(n_i/N)\chi(n_j/N)}{R}
    \sum_{m\equiv b_i b_j/w\bmod q}
          \psi(m/M)^2 C_{t_j}(m,n_i)C_{t_i}(m,n_j).
\end{equation}
The crossed labels are essential. In the square after
Cauchy--Schwarz in $m$, the two conditions
$mn_i\equiv b_j,\ mn_j\equiv b_i\bmod q$ give
$w=b_i b_j/m$ and hence $n_i\in\mathcal I_i(w)$,
$n_j\in\mathcal I_j(w)$. The possible $n_i$ no longer
depend on $j$. Extending the $m$ sum by the smooth weight
before expanding gives
\[
 S^2\ll MR\st_{w\bmod q} z(w)^*B(w)z(w),\qquad
 z_{i n_i}=\overline{c_{t_i}}\alpha_{n_i},\quad
                    \norm{z(w)}_2^2\ll RN/q ,
\]
where $\alpha$ is zero outside its original interval. We used
$K_N\ge1$ to count the elements of a fibre.

The matrix of $C_{p,a}$ on the units modulo $p$ is a permutation
minus the orthogonal projection onto constants. It vanishes on
the zero row and column. Its norm is at most one, as is that of
$C_t$ on the classes modulo $t$ by tensor products. In an
$n$ or $m$ fibre each residue modulo $t$ occurs at most
$O(1+K_N/R)$ or $O(1+K_M/R)$ times. Repeating rows or columns
costs the square root of the largest multiplicity in operator
norm. Thus the square of the norm of one edge $C_t$, with a
smooth factor at each end, is
\begin{equation}\label{eq:edge}
         \ll(1+K_N/R)(1+K_M/R)\ll R^{3.065\sigma-u}.
\end{equation}

Set to zero the blocks of $B(w)$ with
$(t_i,t_j)>R^{3.09\sigma+u}$, obtaining $B_0(w)$.
There are at most $R^{1-3.09\sigma-u+o(1)}$ such labels
in each block row by the divisor bound. Each block has norm
$\ll R^{-1+3.065\sigma-u}$ by \eqref{eq:edge}. The row sum
bound on the symmetric matrix of block norms therefore gives
$\norm{B-B_0}_{\op}\ll R^{-2u-0.025\sigma+o(1)}$.
Since $s$ is even, $\norm{B_0}_{\op}^s\le\tr B_0^s$.
By H\"older in $w$ it suffices to show
\begin{equation}\label{eq:tracegoal}
        \frac1q\st_{w\bmod q}\tr B_0(w)^s
                         \ll R^{-2s(u+0.005\sigma)} .
\end{equation}

\subsect{A cycle with repeated primes}
Read indices modulo $s$. In the trace, a tuple
$\mathbf t=(t_1,\ldots,t_s)$ occurs with weight $R^{-s}$.
Its sum before this weight is
\begin{equation}\label{eq:cycle}
 Z(\mathbf t,w)=
 \sum_{\substack{n_i\equiv w/b_i,\ m_i\equiv b_i b_{i+1}/w\bmod q\\
                                      1\le i\le s}}
 \prod_i\chi(n_i/N)^2\psi(m_i/M)^2
            C_{t_{i+1}}(m_i,n_i) C_{t_i}(m_i,n_{i+1}).
\end{equation}
As a trace on the first fibre this is
$O(R^{1+0.005\sigma+s(3.065\sigma-u)})$ by \eqref{eq:edge}.
Put
\[
 g_i=(t_i,t_{i+1})\le R^{3.09\sigma+u},\quad
 f_i=(t_{i-1},t_{i+1}),\quad
 D_*=\frac{\prod_i t_i}{\rad(\prod_i t_i)},\quad
             \rad(n)=\prod_{p\mid n}p .
\]
Discard tuples with $D_*>R^{1+s(3.1\sigma+u)}$.
Their total weight is at most $R^{-1-s(3.1\sigma+u)+o(1)}$,
since the radical is at most $2^s R^{s-1-s(3.1\sigma+u)}$
and its primes can be assigned to the squarefree labels in
$R^{o(1)}$ ways. Multiplication by the trace bound gives
$O(R^{-2su+(0.005-0.035s)\sigma+o(1)})$ as needed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.94cm,y=1cm,
 every node/.style={inner sep=2pt},thick]
 \foreach \i/\j in {0/{i-1},2/i,4/{i+1},6/{i+2}}{
  \node (n\i) at (\i,0) {$n_{\j}$};}
 \foreach \i/\j in {1/{i-1},3/i,5/{i+1}}{
  \node (n\i) at (\i,-1.15) {$m_{\j}$};}
 \draw (n0) -- node[above right] {$t_i$} (n1);
 \draw (n1) -- node[above left] {$t_{i-1}$} (n2);
 \draw[ink,very thick] (n2) -- node[above right] {$t_{i+1}$} (n3);
 \draw[ink,very thick] (n3) -- node[above left] {$t_i$} (n4);
 \draw (n4) -- node[above right] {$t_{i+2}$} (n5);
 \draw (n5) -- node[above left] {$t_{i+1}$} (n6);
\end{tikzpicture}
\caption{At $m_i$ the two highlighted edges use $t_{i+1}$ and $t_i$.
A prime on the left highlighted edge is isolated there if it
divides neither $t_{i-1}$ nor $t_i$. It can occur elsewhere in
the cycle.}\label{fig:cycle}
\end{figure}

\subsect{Fourier expansion}
Use the periods $U_i=t_{i-1}t_{i+1}$ and $V_i=t_i t_{i+1}$
at $n_i,m_i$ respectively, even in the presence of a gcd.
Let $\mathcal F(\mathbf h,\mathbf k)$ be the average over
$z_i\bmod U_i,y_i\bmod V_i$ of
\[
 \prod_i C_{t_{i+1}}(y_i,z_i)C_{t_i}(y_i,z_{i+1})
                     e_{U_i}(h_i z_i/q)e_{V_i}(k_i y_i/q).
\]
By Poisson summation on each pair of residue conditions,
\begin{equation}\label{eq:poisson}
 Z(\mathbf t,w)=(K_NK_M)^s\sum_{\mathbf h,\mathbf k}
       W(\mathbf h,\mathbf k)\mathcal F(\mathbf h,\mathbf k)
                          e_q(Aw+B/w)
\end{equation}
where
\begin{align}
 W&=\prod_i\widehat{\chi^2}(h_iK_N/U_i)
              \widehat{\psi^2}(k_iK_M/V_i),\notag\\
 A&=\sum_i\frac{h_i}{b_i U_i},\qquad
 B=\sum_i\frac{k_i b_i b_{i+1}}{V_i}\pmod q.\label{eq:AB}
\end{align}
Here $A,B$ denote residues. Truncate the frequencies at
\begin{equation}\label{eq:H}
 H_N=\frac{R^{2+0.01\sigma}}{K_N},\qquad
 H_M=\frac{R^{2+0.01\sigma}}{K_M},\qquad H_i=H_M/g_i .
\end{equation}
The error is smaller than any fixed negative power of $R$
by rapid decay, since the transform arguments at the thresholds
are $\gg R^{0.01\sigma}$. We have
\begin{equation}\label{eq:Hbounds}
 R\le H_N\le R^{1+4.11\sigma},\qquad
 R^{1-6.2\sigma}\le H_i\le H_M\le R^{1+4.11\sigma}.
\end{equation}
In the lower bound on $H_i$ the two occurrences of $u$ cancel.

\subsect{Local factors}
For each prime $p$ retain just the edges whose labels are
multiples of $p$ in Figure~\ref{fig:cycle} around the full
cycle. At every vertex of degree two the period contains $p^2$
but the kernels only depend on the class modulo $p$. Summation
over the lifts forces
\begin{equation}\label{eq:multiples}
                           f_i\mid h_i,\qquad g_i\mid k_i .
\end{equation}
Different connected components use disjoint residue variables.
For a single isolated edge with label divisible by $p$,
and units $\lambda,\mu$ from the Chinese remainder theorem,
the normalized transform is
\[
 p^{-2}\sum_{x,y\bmod p} C_{p,a}(x,y)e_p(\lambda h x+\mu k y)
                      =p^{-3/2} L_p(a\lambda\mu hk).
\]
Indeed the term $xy=a$ gives the Kloosterman sum for unit
frequencies, and the subtracted average gives the centring
constant. If a frequency vanishes, both terms cancel.

Extract $p^{-3/2}$ per edge also on longer components.
There are two edges per occurrence of $p$ in the tuple.
The resulting prefactor in \eqref{eq:poisson} is
\begin{equation}\label{eq:scale}
      (K_NK_M)^s\prod_i t_i^{-3}
            \ll R^{s+0.02\sigma s}(H_N H_M)^{-s}.
\end{equation}
At fixed $\mathbf h$, after the divisibilities
\eqref{eq:multiples}, all components with at least two edges
together contribute an expansion
\begin{equation}\label{eq:additive}
       \sum_\nu c_\nu\prod_j e(\theta_{\nu j} k_j),
             \qquad \sum_\nu |c_\nu|\ll R^{o(1)}\prod_i f_i g_i,
\end{equation}
independent of $w$. To see this use the local residue choices
as indices and keep their additive phases. For a path of $a\ge2$
edges the mean absolute product of kernels is at most $(2/p)^a$
by summing successively at leaves. Relative to the extracted
scale this costs at most $2^a p^{a/2}\le2^a p^{a-1}$.
There are $a-1$ vertices of degree two. For a full cycle
drop one edge of modulus at most one. The loss is at most
$2^{a-1}p^{a/2+1}\le2^{a-1}p^a$, with $a$ vertices of degree
two. Each such vertex supplies a factor $p$ in $\prod f_i g_i$.
The remaining constants cost $R^{o(1)}$ by the divisor bound.
This proves \eqref{eq:additive}. We will also use
\begin{equation}\label{eq:triple}
    \sum_\nu |c_\nu|\ll R^{o(1)}
       \frac{\prod_i f_i g_i}{(t_{j-1},t_j,t_{j+1})}
                            \qquad\text{for each fixed }j.
\end{equation}
A prime in this triple gcd gives four consecutive edges with
labels $t_j,t_{j-1},t_{j+1},t_j$. They are the path
$n_{j-1},m_{j-1},n_j,m_j,n_{j+1}$, with this ordering
of vertices. The component containing the path can have
further edges.
On a path of $a\ge4$ edges we have $a/2\le a-2$,
and on the full cycle $a/2+1\le a-1$. Thus each such prime
saves one factor $p$ over the previous count.
We use just one triple at a time.
The product from isolated edges
is also $O(R^{o(1)})$ by Weil, but we will keep its dependence
on the frequencies when $A$ has small conductor.

\section{How many frequencies to constrain}\label{sec:local}

The sum over $w$ in \eqref{eq:poisson} is a Kloosterman sum.
When its conductor is large, the Weil bound may already
suffice. At intermediate conductors we count some of the
$h_i$ by determinants and one of the $k_i$ by a congruence.
For small conductor of $A$ alone, we will instead keep all
the $k_i$ free for Section~\ref{sec:matching}.

\subsect{Revealing the labels in order}
We need the following variant of \cite[Lemmas 4.1 and 4.2]{Bal}
with a variable number of indices. For $0\le m\le s-2$ take
a divisor $q'$ of $q$ such that
\begin{equation}\label{eq:qsmall}
                      \log_R q'\ge(2+4.2\sigma)m.
\end{equation}
For a tuple let $\mathcal M_m(\mathbf t)$ be the largest
multiplicity of any residue modulo $q'$ as a value of
\[
           \sum_{i=2}^{m+1}\frac{h_i}{b_i t_{i-1}t_{i+1}},
                        \qquad |h_i|\le H_N,\quad f_i\mid h_i .
\]
An empty sum has maximum multiplicity one.

\begin{lem}\label{lem:det}
With the choices above,
\begin{equation}\label{eq:det}
   R^{-s}\sum_{\mathbf t}\mathcal M_m(\mathbf t)
                     \prod_{i=2}^{m+1}f_i
               \ll R^{o(1)}(H_N/R)^m .
\end{equation}
One may sum over all tuples, including those omitted previously.
\end{lem}
\begin{proof}
Fix $t_1,t_2$ and reveal $t_3,\ldots,t_{m+2}$ successively.
At step $i$ the new summand is $C h_i/t_{i+1}$ with
$C=(b_i t_{i-1})^{-1}$ already fixed. For two representations
of one residue, the difference $h$ of their new numerators
satisfies
\begin{equation}\label{eq:fresh}
       h/t\equiv\sum_{j=1}^d a_j u_j\bmod q',
       \qquad |h|,|a_j|\le2H_N,\qquad t=t_{i+1},
\end{equation}
where $d=i-2$ and the $u_j$ are the earlier coefficients
divided by $C$, up to sign.

There is a positive integer $E=R^{O(1)}$ independent of
the new $t$ such that $t\mid E h$ in every such relation.
Indeed take a maximal independent set over $\Q$ of vectors
$(a_j)$ in solutions as $t$ varies. Let its size be $r\le d$,
its fractions $h_\nu^*/t_\nu^*$ and a nonzero minor of
order $r$ be $D$ (one for the empty minor). Cramer's rule
on the integer vectors gives
\[
     D h/t\equiv\sum_{\nu=1}^r D_\nu h_\nu^*/t_\nu^*
                            \bmod q',\qquad
                  |D|,|D_\nu|\le r!(2H_N)^r .
\]
We have not divided by $D$ modulo $q'$. Clearing denominators
gives an integer difference $O_s((H_N R)^{r+1})<q'$ for
large $R$ by \eqref{eq:qsmall}, \eqref{eq:Hbounds} and
$r+1\le m$. We thus have rational equality, proving the
claim with $E=|D|\prod_\nu t_\nu^*$.

For $f=(t,t_{i-1})$, all possible $h_i/f$ for one target
are in a single class modulo $(t/f)/(t/f,E)$.
Since $H_N\ge R$, there are $O((H_N/R)(t/f,E))$ choices.
Each leaves at most the preceding maximum multiplicity.
To pay the new weight $f$, use
\[
 \sum_{t\sim R} f\cdot\gcd(t/f,E)
 \le\sum_{d\mid t_{i-1}}d\sum_{v\le2R/d}(v,E)
      \ll R\tau(t_{i-1})\tau(E)=R^{1+o(1)} .
\]
The mean growth per step is at most $R^{o(1)}H_N/R$.
Sum the unused labels trivially to obtain \eqref{eq:det}.
\end{proof}

\subsect{A weight for two neighbours}
When $m=s-2$ we have the stronger estimate
\begin{equation}\label{eq:weighted}
 R^{-s}\sum_{\mathbf t}
   \frac{g_1 g_2}{(t_1,t_2,t_3)}
   \mathcal M_{s-2}(\mathbf t)\prod_{i=2}^{s-1}f_i
             \ll R^{o(1)}(H_N/R)^{s-2}.
\end{equation}
Indeed the mean of $g_1$ over $t_1,t_2$ is $O(R^{o(1)})$.
When $t_3$ is revealed there is at most one $h_2$ for a
given target since $q'>2H_N$ and its coefficient is a unit.
The weight at this step satisfies
\[
  \frac{g_2 f_2}{(t_1,t_2,t_3)}
        =(t_3,t_2)(t_3,t_1/g_1)=(t_3,t_1t_2/g_1)
\]
by squarefreeness. Its mean over $t_3$ is $O(R^{o(1)})$,
which suffices since $H_N/R\ge1$. The later steps are
unchanged. Reversing the path gives the same estimate with
$g_{s-1}g_{s-2}/(t_s,t_{s-1},t_{s-2})$. The denominators
in these estimates are exactly the triple gcds available
in \eqref{eq:triple}.

The maximum over target residues is important. The omitted
numerators can enter the target with coefficients depending
on all the labels, including the last one revealed.

\subsect{Intermediate and large conductors}
First separate the frequencies according to $d_A=q/(A,q)$.
This uses only $\mathbf h$. On $d_A>R^3$ set
\[
        d=q/(A,B,q),\quad q'=q/d,\quad
          \theta=\log_R d>3,\quad y=\log_R q'.
\]
Here $B$ is the second residue in \eqref{eq:AB}.
There are $R^{o(1)}$ divisors to consider since $q\le R^C$.
The Weil bound \cite[Lemma 10.4]{May} gives
\begin{equation}\label{eq:Weil}
        \frac1q\abs{\st_{w\bmod q}e_q(Aw+B/w)}
                            \le\tau(d)/\sqrt d .
\end{equation}
Both $A$ and $B$ vanish modulo $q'$. We may take absolute
values after this average, retaining these two congruences.

Without the congruences the total cost is
$R^{s+0.02\sigma s+o(1)-\theta/2}$ by \eqref{eq:scale}
and \eqref{eq:Weil}. Indeed the divisibilities
\eqref{eq:multiples} pay for $\prod f_i g_i$ in
\eqref{eq:additive}, as $f_i\le2R\le2H_N$ and $g_i\le H_M$.
Take $m$ maximal subject to \eqref{eq:qsmall} and $0\le m\le s-2$.
The first congruence saves $R^m$ up to $R^{o(1)}$ by
\eqref{eq:det}, summing the other $h_i$ with their divisibilities.
The second congruence fixes $k_1/g_1$ modulo $q'$ for fixed
other $k_i$, since its coefficient is a unit. By
\eqref{eq:Hbounds} it saves
$R^{\min(y,1-6.2\sigma)}$ up to constants uniformly in the
tuple. The two counts involve disjoint frequencies.

It is therefore enough for \eqref{eq:tracegoal} that
\begin{equation}\label{eq:intermediate}
      s-\theta/2-m-\min(y,1-6.2\sigma)<-2.03s\sigma .
\end{equation}
If $m=s-2$, the left side is less than $-0.5+6.2\sigma$.
If $y\le1-6.2\sigma$, it is at most $-c_s/2-y/2$ by
$\theta+y\ge2s+c_s$. In the remaining case use
$y<(2+4.2\sigma)(m+1)$ to get
\[
         -c_s/2+2.1\sigma(s-2)+6.2\sigma
\]
as an upper bound. All three are strictly sufficient.
The margin for the last bound is recorded in
Table~\ref{tab:checks}.

\section{Two free neighbours and the mean over units}\label{sec:matching}

Suppose now that $d_A\le R^3$. For $q'=q/d_A$ we have
$A=0\bmod q'$ and
\[
           \log_R q'\ge 2s+c_s-3>(2+4.2\sigma)(s-2)
\]
for every row of \eqref{eq:table}. We can count $s-2$
numerators by Lemma~\ref{lem:det}, leaving two adjacent
ones free. We first sum the $\mathbf k$ frequencies without
any condition from $B$.

\subsect{A single vertex}
Fix $\mathbf h$ and one term of \eqref{eq:additive}.
At $m_j$ the two incident edges have isolated primes with products
\begin{equation}\label{eq:remainingD}
          d_1=\frac{t_{j+1}}{[f_j,g_j]},\qquad
          d_2=\frac{t_j}{[f_{j+1},g_j]},\qquad D_j=d_1d_2.
\end{equation}
For instance, on the edge $m_j n_j$ one excludes the primes
shared with the other edge at $m_j$ and those shared with
the other edge at $n_j$. This removes $[f_j,g_j]$.
The two remaining factors are coprime and $D_j$ is squarefree.
Since the pairs of positions defining $f_j,f_{j+1}$ are
disjoint, $f_jf_{j+1}\mid D_*$. Consequently
\begin{equation}\label{eq:Dmin}
       4R^2\ge D_j\ge\frac{R^2}{D_*g_j^2}\ge R^{d_*},
                    \qquad d_*=1-4.1(s+2)\sigma .
\end{equation}
Here we use the cutoffs on $D_*,g_j$ and $u\le\sigma$.

Put $k_j=g_j v$. The isolated factors incident to $m_j$
give $L_{D_j}(x_j v)$, where
\begin{equation}\label{eq:multiplier}
        x_j\equiv\lambda_j h_j\bmod d_1,\qquad
        x_j\equiv\mu_j h_{j+1}\bmod d_2
\end{equation}
for units $\lambda_j,\mu_j$ fixed by the tuple, the classes
and $q$. They include $g_j$, coprime to $D_j$.
A nonunit multiplier gives zero identically.
By \eqref{eq:poisson} and \eqref{eq:additive}, the normalized
sum in this variable is
\begin{equation}\label{eq:G}
     G_j(w)=\frac1{H_j}\sum_{|v|\le H_j}\gamma_j(v)
      L_{D_j}(x_jv)e(\theta_j v)e_q(c_j v/w),\quad
           c_j=\frac{g_j b_j b_{j+1}}{t_jt_{j+1}}\bmod q .
\end{equation}
Here $\gamma_j(v)=\widehat{\psi^2}(g_j v K_M/V_j)$ has bounded
supremum and variation and is fixed independently of $\mathbf h$.
The twist $\theta_j$ may depend on all of $\mathbf h$ and
on the selected term of \eqref{eq:additive}, but is independent
of $w$. Also $c_j$ is a unit.

\subsect{Selecting the moment orders}
If $g_j$ is large, $H_j=H_M/g_j$ is short. The same $g_j$
gives a saving in the count \eqref{eq:weighted} when we
leave a neighbouring pair of numerators free. We exploit
both effects by using a higher moment where the sum is short
and lower moments where we can use this saving.

Set
\begin{equation}\label{eq:mj}
 \alpha_j=\log_R g_j,\qquad
 \beta_j=\frac{\alpha_{j-2}+\alpha_{j-1}+\alpha_{j+1}+\alpha_{j+2}}4,
 \qquad m_j=s+36(\alpha_j-\beta_j).
\end{equation}
All $m_j$ are fixed by the tuple. We have
$0\le\alpha_j,\beta_j\le 3.09\sigma+u\le4.09\sigma$, so
$5<m_j<14$ by the table. Also $\sum_j m_j=s^2$ since
each $\alpha_j$ is used equally often in the averages.
Thus $T=\sum_j1/m_j\ge1$. We have
\begin{equation}\label{eq:am}
       \prod_j|G_j(w)|\ll R^{o(1)}\sum_j|G_j(w)|^{m_j}.
\end{equation}
Indeed, first divide by a common bound $R^{o(1)}$ at least one.
For factors in $[0,1]$ the product is at most its $1/T$ power.
The weighted arithmetic mean with weights $1/(T m_j)$ bounds
that power, and undoing the scaling proves \eqref{eq:am}.

\subsect{Averaging before counting}
In the $j$-th summand of \eqref{eq:am} the average over $w$
with weight $1/q$ is bounded, up to a constant, by
\[
  W_j(x_j)=\int_0^1\abs{\frac1{H_j}\sum_{|v|\le H_j}
                         \gamma_j(v)L_{D_j}(x_jv)e(\theta v)}^{m_j}
                      \dd\theta .
\]
Indeed inversion and multiplication by $c_j$ permute the units.
Enlarge to the entire grid and use \eqref{eq:grid} since
$q>4\lceil H_j\rceil$ for large $R$. In particular $W_j$
has lost all dependence on the choice of path phases and
only uses the two neighbouring numerators. We may sum absolute
coefficients in \eqref{eq:triple}. The factors $\prod g_i$
there cancel against $\prod H_i/H_M^s$ when we undo the
normalization in \eqref{eq:G}.

At fixed tuple and fixed unit $x_j$, the multiples of $f_j$
satisfying the first congruence in \eqref{eq:multiplier} with
$|h_j|\le H_N$ number $O(H_N/(f_j d_1))$, since
$(f_j,d_1)=1$ and $f_jd_1\le 2R\le2H_N$. Similarly for
$h_{j+1}$. Hence
\begin{equation}\label{eq:ends}
  \frac{f_j f_{j+1}}{H_N^2}\!
    \sum_{\substack{|h_j|,|h_{j+1}|\le H_N\\f_j\mid h_j,\ f_{j+1}\mid h_{j+1}}}
         W_j(x_j)
       \ll \frac1{D_j}\st_{x\bmod D_j} W_j(x)\ll M_{m_j},
\end{equation}
where $M_{m_j}$ uses these weights scaled by a bounded constant,
$H=H_j$ and $D=D_j$.

\subsect{The two estimates at a vertex}
We show that for some $b_*>s(2u+0.03\sigma)$, with a fixed
gap uniform in $u$,
\begin{equation}\label{eq:weightedmoment}
                      M_{m_j}\ll R^{-2-b_*+2\beta_j+o(1)} .
\end{equation}
The allowed loss $R^{2\beta_j}$ is precisely the geometric mean
of the two products of neighbouring gcds in \eqref{eq:weighted}
after rotation.

Put $R_j=R/g_j$ and $\lambda=3.05\sigma-u$.
The two isolated factors in \eqref{eq:remainingD} give
$D_j\le4R_j^2$, and
\[
       R_j R^{-\lambda}\le H_j\le R_j R^{4.11\sigma}
                                \le R_j^{1.051}
\]
by $4.11\sigma/(1-4.09\sigma)<0.051$. If $D_j\ge R_j$,
apply Lemma~\ref{lem:moment} at scale $R_j$ with
$\eta=\lambda/(1-\alpha_j)<0.08$. This yields
$M_{m_j}\ll R^{-2-\rho_j+o(1)}$, where
\[
       \rho_j=(m_j-5)(1-\alpha_j)/18-2\alpha_j
                                         -(m_j+13)\lambda/9 .
\]
On inserting \eqref{eq:mj} we obtain
\begin{align*}
 \rho_j+2\beta_j
    &=(s-5)/18-(s+13)\lambda/9\\
    &\quad-((s-5)/18+2\alpha_j+4\lambda)\alpha_j
                                 +(2\alpha_j+4\lambda)\beta_j\\
    &\ge (s-5)/18-(s+13)\lambda/9
                    -((s-5)/18+18.4\sigma)4.09\sigma =: b_1 .
\end{align*}
Here $2\alpha_j+4\lambda\le18.38\sigma$.
The coefficient 36 makes the remaining coefficient of
$\beta_j$ nonnegative. Subtracting $s(2u+0.03\sigma)$ from
$b_1$ gives a decreasing function of $u$, so use $u=\sigma$.

If $D_j<R_j$, apply \eqref{eq:mfour} and \eqref{eq:complete}
directly with $D_j\ge R^{d_*}$ from \eqref{eq:Dmin}.
The fourth moment costs at most
$R^{-1+6.2\sigma-d_*/2+o(1)}$ and each further factor saves
at least $\min(0.5-6.2\sigma,d_*/2)$ in the exponent up to $o(1)$.
Thus $M_{m_j}\ll R^{-2-b_2+o(1)}$, where
\[
 b_2=1-6.2\sigma+d_*/2+
 (s-4-36\cdot4.09\sigma)\min(0.5-6.2\sigma,d_*/2)-2 .
\]
Table~\ref{tab:checks} proves \eqref{eq:weightedmoment} with
$b_*=\min(b_1,b_2)$.

\begin{table}[ht]
\centering
\begin{tabular}{ccccc}
\toprule
$s$&$d_*$&$c_s/2-2.1\sigma(s-2)-6.2\sigma-b$&
             $b_1-b$&$b_2-b$\\ \midrule
 6 &0.89504&0.0143&0.0012&0.0728\\
 8 &0.70070&0.0142&0.0042&0.2113\\
10 &0.50800&0.0170&0.0035&0.1390\\
12 &0.36860&0.0178&0.0316&0.0240\\
\bottomrule
\end{tabular}
\caption{Power margins with $u=\sigma$ and $b=2.03s\sigma$.
The last three columns are rounded down. The third is for
\eqref{eq:intermediate}.}\label{tab:checks}
\end{table}

\subsect{Paying for the shorter sums}
Rotate the tuple so that $j=s$. For fixed $h_s,h_1$ the
congruence $A=0\bmod q'$ determines the target for the other
$s-2$ indices. Bound the number of completions by
$\mathcal M_{s-2}(\mathbf t)$. Use \eqref{eq:ends} and
\eqref{eq:weightedmoment} at this tuple. We have
\[
 R^{2\beta_s}=\sqrt{g_1 g_2 g_{s-1}g_{s-2}}
                 \le (g_1g_2+g_{s-1}g_{s-2})/2.
\]
For the first term use \eqref{eq:triple} with central index
2 and \eqref{eq:weighted}. For the second use the triple
centred at $s-1$ and the reversed count. This uses the
minimum of the two bounds in \eqref{eq:triple} before
separating the terms, so requires no simultaneous gain for
two triples containing the same prime.

Including \eqref{eq:scale} and the $R^{o(1)}$ choices of
$q'$, the total contribution to \eqref{eq:tracegoal} is
\[
 \ll \frac{R^{s+0.02\sigma s+o(1)}}{(H_NH_M)^s}
     H_M^s\left(\frac{H_N}{R}\right)^{s-2}
              H_N^2 R^{-2-b_*}
       = R^{0.02\sigma s-b_*+o(1)} .
\]
This suffices for \eqref{eq:tracegoal}. Together with
\eqref{eq:intermediate} and the discarded tuples this proves
Proposition~\ref{prop:centre}.

\section{Returning to primes}\label{sec:sieve}

We prove Theorem~\ref{th:family}. First take $f=\Lambda$.
The reduction to products is the one in \cite[\S7]{Bal}.
We record its details relevant to uniformity. All logarithmic
savings below can be taken arbitrarily large before summing over
the subdivisions. Put $\mathcal L=\log X$.

\subsect{Products and endpoints}
The classical Bombieri--Vinogradov theorem handles
$l\le X^{1/2}\mathcal L^{-B_1}$ for $B_1$ sufficiently large.
Use a grid of spacing $X\mathcal L^{-B_2}$ for $y$ and discard
the initial segment up to this spacing. Together these changes
cost
\[
  \ll \mathcal L\sum_{l\le Y}
             \left(\frac{X\mathcal L^{-B_2}}{\varphi(l)}+1\right)
     \ll X\mathcal L^{2-B_2}+Y\mathcal L .
\]
Choose $B_2>A+5$ and sum over all grid points.

Use Heath-Brown's identity \cite{HB} on $n\le X$,
\[
  \Lambda=\sum_{j=1}^6(-1)^{j-1}\binom{6}{j}
       \mu_{\le X^{1/6}}^{*j}*1^{*(j-1)}*\log ,
\]
where $\mu_{\le Z}(n)=\mu(n)\ind_{n\le Z}$, and $1$ is the
constant function. Use the smooth partitions of
\cite[(7.1)--(7.3)]{Bal} of relative width
$O(\mathcal L^{-B_3})$, keeping the sharp bounds on the
M\"obius factors. On each free factor the normalized weight
in scale coordinates is supported on $[1,2]$ and satisfies
$\norm{\psi^{(j)}}_\infty\ll ((j+1)\mathcal L)^{Cj}$
for some fixed $C$. Here one takes differences of dilates
of a Gevrey cutoff of order two and divides a logarithmic
weight by $\mathcal L$. The boxes meeting a product boundary
can be discarded together. Their absolute contribution per
integer is bounded by $O(\mathcal L\tau(n)^{12})$ in intervals
of relative width $O(\mathcal L^{-B_3})$. By
\cite[Lemma 10.9]{May} with shift zero, the cost summed
over $l\le X^{0.51}$ is $O(X\mathcal L^{C'-B_3})$ per
endpoint, with $C'$ independent of $B_3$. Indeed the intervals
can be enlarged to lengths at least $X^{0.99}$, and
$\sum_{l\le Y}\tau(l)^C/l\ll\mathcal L^{O_C(1)}$.
Take $B_3$ sufficiently large in terms of $A,B_2$.

There are only $\mathcal L^{O(1)}$ boxes. Write $x$ for the
product of the scale parameters of a remaining box, so that
$X\mathcal L^{-O(1)}\le x\ll X$. As in \cite[\S7]{Bal} the
scale of any group is the product of its scales, its integers
are in the associated dyadic interval, and its coefficients
are bounded by a fixed power of $\tau$ up to constants.
Factors supported only at one are absorbed as scalars.
Every group of size $N\ge x^{0.4}$ obeys \eqref{eq:sw}
by \cite[(7.3)]{Bal}. In particular the auxiliary integer
$d$ in \eqref{eq:sw} is allowed. The proof holds all but
a variable of length at least $x^{0.03}$ fixed and uses
Siegel--Walfisz for the M\"obius function or elementary
counting on that variable.

We also use \cite[(7.4)]{Bal} in the following form.
For $x^{0.4}\le N,M\le x^{0.6}$, $NM=x$, and such groups
$\alpha,\beta$, write $F_k(n)=(\alpha*\beta)(n)\ind_{(n,k)=1}$.
For fixed $\eta>0$ we have
\begin{equation}\label{eq:below}
       \sum_{v\le x^{1/2-\eta}}\tau(v)\mathcal E(F_k;v)
                    \ll_{D,\eta} \tau(k)^{C_1} x\mathcal L^{-D}
\end{equation}
for every $D>0$, with $C_1$ independent of $D$. This is
the convolution estimate from the multiplicative large sieve,
using \eqref{eq:sw} for small conductors.

\subsect{From two fifths to the balanced interval}
Pick one set of witnesses of Theorem~\ref{th:family} per
modulus. Use dyadic intervals for them and for their
complementary factors as needed. This changes their exponents
in base $x$ from those in base $X$ by $o(1)$.
At each stage we may forget unnecessary witnesses, retaining
one representation per modulus before enlarging the sum of
nonnegative maxima. A factorization of the modulus with
dyadic sizes $Q,R$ gives $QR=x^{1/2+\delta}$, where
$-o(1)\le\delta\le\delta_0+o(1)$ and $QR\ge\sqrt x\,(\log x)^{-C}$
for fixed $C$.

Suppose a subproduct of the scales has exponent in $[0.4,0.6]$.
Take the shorter of the group and its complement to have
size $N=x^\nu$, $0.4\le\nu\le0.5$. Choose $\eta>0$ sufficiently
small depending on the fixed margins in the theorem.
Put
\[
        \nu_*=0.5-w+3\delta_0+\eta,\qquad
        \nu_c=0.5-3\delta_0-\eta .
\]
We may use dyadic representatives for $w$, decreasing
the available margins by $o(1)$. By \eqref{eq:budget},
$0.4<\nu_*<\nu_c$ for small enough $\eta$.

For $0.4\le\nu\le\nu_*$ use Proposition~\ref{prop:away}
with the variable factor $R_*$, the common divisor $G_*$
of the fixed factor in that proposition and $E_i$ as its
three prescribed divisors of the variable factor.
Indeed $R\gap Q$ by $\rho\le0.14$. Write
$\delta_+=\max(\delta,0)$, so $\delta_+=\delta+o(1)$
and $Z=x^{2\delta_+}$. We have
\begin{align*}
 \log_x(K/Z)&\ge \rho-0.1-3\delta_0-o(1),\\
 \log_x(G L_1 L_2 L_3 Z^2 K/R)
       &\le\gamma+e_1+e_2+e_3+6\delta_0-w+\eta+o(1).
\end{align*}
These have the required signs with fixed gaps by
\eqref{eq:big} and \eqref{eq:budget}. The last inequality of
\eqref{eq:away} follows from \eqref{eq:gain}, as in
\eqref{eq:ineq}. On $\nu_*\le\nu\le\nu_c$ use
Proposition~\ref{prop:away} with variable factor $W$ and
$G=L_1=L_2=L_3=1$. The endpoints lie strictly inside
\eqref{eq:interval}, and $w<b_0$ with a fixed gap.
This covers the whole range below $\nu_c$.

\subsect{Changing the factorization at the centre}
Take $\nu_c\le\nu\le0.5$. We use only $V\mid l$ from
\eqref{eq:centre}. Discard moduli of powerful part greater
than $x^\eta$ using the count in Section~\ref{sec:reduce}
and the bound $x^{o(1)}(x/l+1)$ for the discrepancy.
The cost saves a power on summing over dyadic intervals.
Let $t$ be the product of the primes of $V$ occurring just
once in $l$. Then $t$ is squarefree, $l=qt$ with $(q,t)=1$
and $z-\eta-o(1)\le\log_x t\le z+o(1)$.
Expand the class indicator at the primes of $t$ to get
\begin{equation}\label{eq:peel}
         \Delta_{qt}=J_t\Delta_q+
             \sum_{\substack{rh=t\\r>1}}J_h I_q C_r ,
\end{equation}
where $C_r=\prod_{p\mid r}(I_p-J_p)$ at the product $mn$
agrees with \eqref{eq:kernel}. The residue class in each
factor is the projection of the chosen class modulo $l$.

First consider $qr\ge x^{1/2-\eta}$. On dyadic ranges put
$\beta=\log_x R$ for $r\sim R$ and $\delta'=\log_x(QR)-1/2$
for $q\sim Q$. Since $h\le x^{\delta_0+\eta+o(1)}$,
\[
 -\eta-o(1)\le\delta'\le\delta_0+o(1),\qquad
 z-\delta_0-2\eta-o(1)\le\beta\le z+o(1).
\]
The two sides of \eqref{eq:centre} imply respectively
$\delta_0/\beta<\sigma$ and $R^{2s+c_s}\le q\le R^C$
for a fixed $C$, with room to spare. Use
$u=\max(0,\delta'/\beta)$ in Proposition~\ref{prop:centre}.
Up to $o(1)$, the exponents in base $R$ of $N/q,M/q$ are
\[
       1+\frac{\nu-1/2-\delta'}{\beta},\qquad
       1+\frac{1/2-\nu-\delta'}{\beta}.
\]
The first lies in $[1-4.1\sigma,1+0.005\sigma]$, and the second
in $[1-4.1\sigma,1+3.06\sigma-u]$ with fixed margins, taking
$\eta/\beta$ smaller than $0.001\sigma$. This can be done
uniformly since \eqref{eq:centre} bounds $\beta$ away from zero.

For fixed $h,q$ insert $(mn,h)=1$ in the two sequences
separately. For each $r$ the modulus is determined, so both
classes in \eqref{eq:local} and a phase removing the absolute
value may be chosen independently. The coefficient bounds
cost $x^{o(1)}$. Summing over $q$ and over $h$ with weight
$1/\varphi(h)$ gives at most
\[
       x^{o(1)} Q\sqrt{x} R^{1-u-0.005\sigma}
          =x^{1+o(1)} x^{\delta'} R^{-u-0.005\sigma}.
\]
This saves a fixed power since $x^{\delta'}\le R^u$.

For $qr<x^{1/2-\eta}$ use the identity, valid for $r>1$,
\[
                 I_q C_r=\sum_{ij=r}\mu(i)J_i\Delta_{qj}.
\]
The subtracted averages cancel since $J_i J_{qj}=J_{qr}$.
For fixed $h,i$ the weight $J_h J_i$ imposes coprimality
to $hi$ with a factor $1/\varphi(hi)$. Each modulus $v=qj$
occurs at most $\tau(v)$ times. Use \eqref{eq:below} and
$\sum_{h,i\le x}\tau(hi)^{C_1}/\varphi(hi)\ll\mathcal L^{O(1)}$.
The same reasoning applies to $J_t\Delta_q$ in \eqref{eq:peel}
since $z-\delta_0>0$ with a fixed margin.

\subsect{When no subproduct lies in the interval}
If a single exponent exceeds $0.6$, this is a free variable.
For fixed other variables, counting in one class and partial
summation bound the discrepancy by $\mathcal L^{O(1)}$,
giving at most $x^{0.4+o(1)}$ per modulus. Otherwise all
exponents are below $0.4$. Combine the exponents at most
$0.2$ into a sum $m$. Starting at zero and adding these in
order cannot cross $[0.4,0.6]$, hence $m<0.4$.
Starting from any of the remaining exponents $z_i$ gives
$m+z_i<0.4$. The $z_i$ are in $(0.2,0.4)$ and any two sum
to more than $0.6$. Thus there are exactly three. Adding
the three inequalities $m+z_i<0.4$ gives $m<0.1$.

These three variables are free of the M\"obius cutoffs.
Apply \cite[Proposition 5.4]{May} with their three smooth
weights and a divisor-bounded coefficient on the complementary
group. A group supported only at one can use scale $3/4$.
For the modulus use $R_*$ and $l/R_*$. The condition needed is
\[
        m<\min\left(\rho-4\delta,\
                   (0.5+\delta-\rho)/2-2\delta\right)
\]
with a fixed gap. Both entries exceed $0.1$ with a gap by
\eqref{eq:big} and $\delta_0\le0.000225$.

\subsect{Prime powers}
Restoring the weights, partitions and grid gives
\eqref{eq:goal} for $\Lambda$. For $k=2,3$ the congruence
$z^k\equiv a\bmod l$ with $(a,l)=1$ has at most
$(2k)^{1+\omega(l)}=X^{o(1)}$ solutions modulo $l$, by the
unit groups at prime powers. Here $\omega(l)$ counts the
distinct prime factors. Thus squares and cubes cost
$O((\sqrt X+Y)X^{o(1)})$ in the summed discrepancies,
including the main terms. Powers with $k\ge4$ cost at most
$O(Y X^{1/4}\mathcal L^2)$ even without the congruence.
Partial summation on the weighted primes preserves both
maxima and completes the proof of Theorem~\ref{th:family}.

\section{Counting the moduli once}\label{sec:density}

We finish Theorem~\ref{th:main}. The analytic part has already
been proved. The issue is that one integer can have many sets of
witnesses. We will count it by reading its prime factors in a
fixed range, from large to small, stopping as soon as the factors
read so far suffice. Smaller factors may then be left unspecified.

\subsect{Tests on intervals of prime factors}
In this section measure exponents in units of $h=10^{-6}$,
writing $[n]_X=\log_X n/h$. We have $[Y]_X=500010$ and
$b_0/h=99970$. The union in \eqref{eq:centre} contains all
exponents between $1100$ and $37800$ in these units with the
required margin. Indeed the rows overlap, and
$10(1+1/0.011)<920$, $500000/13.2>37878$.
Partition $[T,B)$, with $T=1100$, into $n$ bins
\[
 [t_i,t_i+W),\qquad t_i=T+i W,\quad 0\le i<n,\qquad
 n=\left\lfloor\frac{119000-T}{W}\right\rfloor,\quad B=T+nW .
\]
Here $W$ is an integer bin width, unrelated to the earlier divisor.
Use up to five distinct primes whose exponents are in these
bins. Given their bin indices, let $a[S],b[S]$ be the sums of
lower and upper endpoints on a subset $S$ of the positions.
They bound the exponent of the product on $S$.
Take $w$ to be the maximum of $a[S]$ over $b[S]<99970$,
including the empty set.

For the product of a subset $r$ require
$a[r]>100040$ and $b[r]\le140000$.
Use either of the following tests.
\begin{enumerate}
\item Partition $r$ into nonempty $d,e$. For some $j=0,1,2$ require
\begin{equation}\label{eq:test1}
       w>(j+1)b[e]+60,\qquad
          5(99970-b[d])>(3-j)b[e].
\end{equation}
Use the product on $e$ as $E_1$ and as $j$ of $E_2,E_3$,
with the remaining divisors and $G_*$ equal to one.
The second inequality is \eqref{eq:gain} after moving all
occurrences of the same exponent to one side.
\item Take a subset $g$ of the complementary positions with
\begin{equation}\label{eq:test2}
              5(b[r]-99970)<a[g],\qquad w>b[g]+60.
\end{equation}
Use its product as $G_*$ and take all $E_i=1$.
\end{enumerate}
In both cases a subset realizing $w$ provides the divisor in
\eqref{eq:budget}. It is allowed to meet any of the other
subsets. These integer comparisons imply all strict inequalities
with gaps at least $10^{-6}$ in the original exponents.
Require also that the last bin read have upper endpoint at most
$37800$, so a prime in it supplies the central divisor $V$.

For example, with $W=300$ and primes in the bins starting at
$92300$ and $19100$, the upper ends are $92600$ and $19400$.
Use $d,e$ in that order. Then $w\ge92300$ and $j=2$ works
since $5(99970-92600)>19400$. The position in the second
bin is used for the central condition and for all three $E_i$.

\subsect{The residual integers}
For $T\le t<B$ an integer, let $A_t(U)$ count the positive
integers in $(cU,U]$ with no prime factor $p$ satisfying
$t\le[p]_X<B$. Fix $0\le c<1$. For $0\le i<500010$ let
\begin{equation}\label{eq:rec}
 F_i(t)=
 \begin{cases}
  1,&i<t,\\[2mm]
  \displaystyle\left\lfloor
     \frac{\sum_{j=i+1-t}^{i-1}F_j(t)
                    +\sum_{j=0}^{i-1-B}F_j(t)}{i+1}
                    \right\rfloor_{12},&i\ge t ,
 \end{cases}
\end{equation}
where $\lfloor\cdot\rfloor_{12}$ rounds down to a multiple of
$10^{-12}$ and an empty sum is zero.

\begin{lem}\label{lem:residual}
For $U=X^{vh}$ with $i\le v\le i+1$ one has
\[
              A_t(U)\ge (F_i(t)-o(1))(1-c)U
\]
uniformly on compact subintervals of $v>0$.
\end{lem}
\begin{proof}
For $i<t$ all the integers are allowed with at most one
exception at the upper endpoint. Assume the assertion at the
earlier indices. Weight each allowed integer $m$ by
\[
                 \frac{\sum_{p\mid m}\log p}{(i+1)h\log X}\le1 ,
\]
using distinct prime divisors. Extract $p$ with
$j<v-[p]_X<j+1$ for an index $j$ in \eqref{eq:rec}.
In the first sum $[p]_X<t$, and in the second $[p]_X>B$.
The ranges of $p$ are disjoint and each such prime may be
combined with every residual integer counted by $A_t(U/p)$.
This counts the term for $p$ once even if $p^2\mid m$.

First restrict $v-[p]_X$ to be at least $\xi$ for fixed
$0<\xi<1$. The induction hypothesis is then uniform. By
Mertens' estimate for $\sum_{p\le x}(\log p)/p$, each complete
interval in these units contributes $h\log X+O(1)$ to the
sum of $(\log p)/p$, uniformly in its endpoints.
The restriction can shorten only the interval $j=0$,
at cost $O(\xi)$ after normalization. Substitute the induction
bounds, take the lower limit, then let $\xi$ tend to zero.
Rounding down preserves the resulting inequality.
\end{proof}

\subsect{Disjoint selections}
Read the nonempty bins in decreasing order, treating all primes
of a bin together. For a lower bound keep only selections with
two to five distinct primes, each occurring to exponent one
in the part read. Stop at the first successful group, using the
tests above on all the primes read. For a nonincreasing list
$i_1,\ldots,i_k$ ending in $i$, require the cofactor to avoid
all prime factors of exponent in $[t_i,B)$. Thus the selected
primes are exactly the factors of the integer in that interval.
In a given bin each unordered set of primes is used only once.

In a recursion that adds one prime at a time, after a successful
prefix the next index, if any, must equal the last index.
Indeed the residual condition already covers all smaller
bins if we have finished this bin. A further prime in the same
bin was excluded by that condition, and the success persists
since the same subsets are still available. Two retained lists
ending in different bins therefore cannot count the same integer.
If their last bins agree, the residual condition forces the
same multiset of bins. This proves disjointness even when a
successful prefix is extended within its last bin.

\subsect{A rational lower bound}
For a retained list put
\[
     L=500010-\sum_{\nu=1}^k(t_{i_\nu}+W),\quad
     U_0=L+kW,\qquad S=500000 .
\]
Ignore lists with $L\le0$. The exponent of $Y/(p_1\cdots p_k)$
lies in $[L,U_0]$. Define integers
\[
    C=\left\lfloor S\min_{L\le j<U_0} F_j(t_i)\right\rfloor,
          \qquad M_i=\left\lfloor\frac{2WS}{2t_i+W}\right\rfloor .
\]
Lemma~\ref{lem:residual} gives the required lower bound for
the cofactor uniformly over the choices of the primes.
The sum of reciprocals of primes in bin $i$ tends to
$\log(1+W/t_i)\ge M_i/S$ by Mertens' theorem and convexity
of $1/x$. Equal primes in this product of sums cost $o(1)$
since $\sum_{p\ge X^{Th}}p^{-2}=o(1)$. For $m_j$ occurrences
of bin $j$ divide by $m_j!$ for permutations. The resulting
contribution to the lower limit in \eqref{eq:percentage}
is at least
\begin{equation}\label{eq:rat}
            \frac{C\prod_{\nu=1}^k M_{i_\nu}}
                         {S^{k+1}\prod_j m_j!}.
\end{equation}
The number of lists is fixed independently of $X$ and the
argument is valid for each fixed $c$.

\subsect{Finite calculation}
Table~\ref{tab:result} gives the sum of \eqref{eq:rat}
at $W=300$, so that $n=393$ and $B=119000$.
Use the common denominator $120S^6$. The program in
Appendix~\ref{app:code} computes just the numerator, grouped
by the number of primes read.
\begin{table}[ht]
\centering
\begin{tabular}{cr}
\toprule
$k$&Numerator at denominator $120S^6$\\ \midrule
2&$92382841340877840000000000000000000$\\
3&$383991681253417390613765000000000000$\\
4&$248862394860008357116521303017500000$\\
5&$82550556143422369934934342086891468$\\ \midrule
Total&$807787473597725957665220645104391468$\\
\bottomrule
\end{tabular}
\caption{Disjoint lower bounds using bins of width $300$ in
units of $10^{-6}$ of the exponent in base $X$.}\label{tab:result}
\end{table}
Thus the lower limit in \eqref{eq:percentage} is at least
\[
  \frac{807787473597725957665220645104391468}
       {1875000000000000000000000000000000000}>0.43081 .
\]
This proves Theorem~\ref{th:main}. The enumeration is a lower
bound only. For example, it does not try mixed choices of
nontrivial $G_*$ and $E_1$. With the single change $W=1000$
one gets $774126128428942404699369667746664604$ over the
same denominator, already greater than $0.4128$.

\appendix
\section{Reproducing the integer calculation}\label{app:code}

In the source file \texttt{certificate.tex} the literal text
between the two verbatim delimiters is the complete program.
Save it as \texttt{density.cpp}. For example, with GCC supporting
signed 128-bit integers, use

\smallskip
\noindent\texttt{g++ -O3 -std=c++17 -fopenmp density.cpp -o density}\\
\texttt{OMP\_NUM\_THREADS=4 ./density}
\smallskip

\noindent The computation took about eight minutes with four
threads and GCC 14.2 on Linux. Allow 100 MiB of memory.
Omitting the OpenMP option gives the same integer sum in a
serial traversal. For a check taking a few seconds with four
threads, change \texttt{width=300} to \texttt{width=1000}.
The final exit test checks the weaker bound $2/5$ in either
case. The comparison with $0.43$ uses the printed fraction.

The prefix sums in \texttt{build} implement \eqref{eq:rec}
in units of $10^{-12}$. The program stores $C$ in
\texttt{residual[i][k][s]} for a list of length $k$, last index $i$ and
sum of indices $s$. This suffices since the bins have equal
width. In \texttt{visit}, \texttt{run} is the multiplicity
of the last bin and \texttt{mult} is $\prod_j m_j!$.
The subset sums for the first $k$ positions are stored in the
first $2^k$ entries, unchanged on return from a deeper call.
The pruning test with \texttt{max\_count-k} discards a branch
only when even the largest possible sum of lower endpoints
cannot exceed $100040$. Each starting index has its own
accumulator.

All indices and endpoints fit in signed 32-bit integers.
The prefix sums are at most $500010\cdot10^{12}$ and their
differences and additions fit in signed 64-bit integers.
Products of the $M_i$ and accumulated numerators use signed
128-bit integers. Each $M_i,C$ is at most $S$, the
multiplicity factor divides $120$, and the disjoint lower
bounds sum to at most one. All terms are nonnegative, so
the total bounds every partial sum at the common denominator.
Finally $5\cdot120S^6<2^{127}$. No logarithms or floating
point operations are used in the program.

\begingroup\footnotesize
\begin{verbatim}
// An integer lower bound for the proportion of admissible moduli.
#include <algorithm>
#include <array>
#include <cassert>
#include <cstdint>
#include <iostream>
#include <string>
#include <vector>

using Wide = __int128_t;
using I = std::int64_t;
constexpr int max_count=5, width=300, start=1100, n=(119000-start)/width;
constexpr int stop=start+width*n, level=500010, scale=500000;
constexpr I prec=1000000000000;
constexpr int M=1<<max_count, factorial=120;
constexpr Wide power(int m) {return m ? scale*power(m-1) : 1;}
constexpr Wide denominator=factorial*power(max_count+1);
std::string decimal(Wide x) {
    return (x<10 ? "" : decimal(x/10))+std::to_string(int(x%10));
}
int mass[n], residual[n][max_count+1][n*max_count];

void build(int i) {
    const int t=start+i*width;
    mass[i]=I(2)*width*scale/(2*t+width);
    std::vector<I> prefix(level+1);
    for (int j=0; j<level; ++j) {
        I value=prec;
        if (j>=t)
            value=(prefix[j]-prefix[j+1-t]+prefix[std::max(0,j-stop)])/(j+1);
        assert(value>=0 && value<=prec);
        prefix[j+1]=prefix[j]+value;
    }
    for (int k=2; k<=max_count; ++k)
        for (int s=k*i; s<=k*(n-1); ++s) {
            const int right=level-k*start-s*width, left=right-k*width;
            if (left<=0) continue;
            I bound=prec;
            for (int j=left; j<right; ++j)
                bound=std::min(bound,prefix[j+1]-prefix[j]);
            residual[i][k][s]=bound/(prec/scale);
        }
}

// At depth k the first 2^k entries are all subset sums of bin endpoints.
struct Search {
    std::array<int,M> a{}, b{};
    std::array<Wide,max_count+1> value{};
    bool good(int full) const {
        int w=0;
        for (int d=1; d<=full; ++d)
            if (b[d]<99970) w=std::max(w,a[d]);
        for (int r=1; r<=full; ++r) {
            if (a[r]<=100040 || b[r]>140000) continue;
            for (int e=(r-1)&r; e; e=(e-1)&r) {
                int d=r^e;
                for (int j=0; j<=2; ++j)
                    if (w>(j+1)*b[e]+60 && 5*(99970-b[d])>(3-j)*b[e])
                        return true;
            }
            if (5*(b[r]-99970)>=w) continue;
            int free=full^r;
            for (int g=free; g; g=(g-1)&free)
                if (5*(b[r]-99970)<a[g] && w>b[g]+60) return true;
        }
        return false;
    }
    void visit(int i,int k,int s,int run,int mult,Wide weight) {
        const int lo=start+i*width, hi=lo+width, bit=1<<(k-1), full=2*bit-1;
        if (k==max_count && (hi>37800 || residual[i][k][s]==0)) return;
        for (int x=0; x<bit; ++x) {
            a[bit+x]=a[x]+lo;
            b[bit+x]=b[x]+hi;
        }
        if (a[full]+(max_count-k)*lo<=100040) return;
        bool accepted=hi<=37800 && k>=2 && good(full);
        if (accepted)
            value[k]+=weight*residual[i][k][s]*(factorial/mult);
        if (k==max_count) return;
        // A smaller bin would have been covered already. Extending the
        // last bin is always allowed since the residual excludes that bin.
        if (!accepted)
            for (int j=0; j<i; ++j)
                visit(j,k+1,s+j,1,mult,weight*mass[j]);
        visit(i,k+1,s+i,run+1,mult*(run+1),weight*mass[i]);
    }
};

int main() {
    #pragma omp parallel for schedule(dynamic)
    for (int i=0;i<n;++i) build(i);
    std::array<Search,n> work{};
    #pragma omp parallel for schedule(dynamic)
    for (int i=0;i<n;++i)
        work[i].visit(i,1,i,1,1,mass[i]);
    Wide total=0;
    for (int k=2;k<=max_count;++k) {
        Wide partial=0;
        for (auto& obj : work) partial+=obj.value[k];
        partial*=power(max_count-k);
        std::cout << k << "  " << decimal(partial) << '\n';
        total+=partial;
    }
    std::cout << decimal(total) << " / " << decimal(denominator) << '\n';
    return !(5*total>2*denominator);
}
\end{verbatim}
\endgroup

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in developing
the arguments, writing the manuscript and calculation, checking
the references and conducting internal reviews. The integer
calculation concerns the lower density in Theorem~\ref{th:main}.
The arguments are proposed proofs. No part is claimed to
have been verified and understood by a human. The results
have not been formally verified in Lean.


\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{2.5pt}

\bibitem{Bomb}
E.~Bombieri, \emph{On the large sieve}, Mathematika \textbf{12}
(1965), 201--225. \doi{10.1112/S0025579300005313}.

\bibitem{BFI}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec,
\emph{Primes in arithmetic progressions to large moduli},
Acta Math. \textbf{156} (1986), 203--251.
\doi{10.1007/BF02399204}.

\bibitem{BFIerr}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec,
\emph{Some corrections to an old paper}. \arp{1903.01371v1}.

\bibitem{EH}
P.~D.~T.~A.~Elliott and H.~Halberstam,
\emph{A conjecture in prime number theory},
Symposia Mathematica \textbf{4} (1970), 59--72.
\href{https://zbmath.org/0238.10030}{Zbl 0238.10030}.

\bibitem{FKM}
\'E.~Fouvry, E.~Kowalski and Ph.~Michel,
\emph{A study in sums of products},
Philos. Trans. Roy. Soc. A \textbf{373} (2015), no. 2040,
20140309. \doi{10.1098/rsta.2014.0309}.
Cited version \arp{1405.2293v2}.

\bibitem{HB}
D.~R.~Heath-Brown, \emph{Prime numbers in short intervals and a
generalized Vaughan identity}, Canad. J. Math.
\textbf{34} (1982), 1365--1377. \doi{10.4153/CJM-1982-095-9}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, 2004.
\doi{10.1090/coll/053}.

\bibitem{KC}
C.~Karalis and R.~Cleveland, \emph{One residue class for almost
all moduli up to $x^{1-\varepsilon}$, and the prime factors of
$N-p$}, version 2, 2026. \doi{10.5281/zenodo.24891561}.

\bibitem{KMS}
E.~Kowalski, Ph.~Michel and W.~Sawin,
\emph{Stratification and averaging for exponential sums:
bilinear forms with generalized Kloosterman sums},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{21} (2020),
1453--1530.
\href{https://doi.org/10.2422/2036-2145.201805_002}{\texttt{10.2422/2036-2145.201805\_002}}.
Cited version \arp{1802.09849v5}.

\bibitem{LiMulti}
R.~Li, \emph{Primes in arithmetic progressions to large moduli
with multilinear weights}. \arp{2611.29075v2}.
See also \href{https://hexagonmath.org/2612.01824v1}{Hexagon 2612.01824v1}.

\bibitem{MayI}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli I: Fixed residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1542. \doi{10.1090/memo/1542}.

\bibitem{May}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli III: Uniform residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1544. \doi{10.1090/memo/1544}.
Cited version \arp{2006.08250v1}.

\bibitem{Myung}
W.~Myung, \emph{Primes in arithmetic progressions to large moduli
beyond $21/40$ (fixed residue) and beyond $1/2$ with uniform
residue classes}, version 1.0.1, 2026.
\doi{10.5281/zenodo.24753126}.

\bibitem{Bal}
B.~Pouly, \emph{Primes in arbitrary residue classes to moduli
with prescribed divisors}, preprint, 2026.
\doi{10.5281/zenodo.25442357}.

\bibitem{Vino}
A.~I.~Vinogradov, \emph{On the density conjecture for
Dirichlet $L$-series}, Izv. Akad. Nauk SSSR Ser. Mat.
\textbf{29} (1965), 903--934. English translation, Amer.
Math. Soc. Transl. (2) \textbf{82} (1969), 9--46.
\doi{10.1090/trans2/082/02}.

\end{thebibliography}
\end{document}